\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor,graphicx}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Nine series of Sun for 1/pi with squares of trinomial coefficients},
 pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Om}{\Omega}
\newcommand{\cN}{\mathcal N}
\newcommand{\cD}{\mathcal D}
\newcommand{\fD}{\mathfrak D}
\newcommand{\OmN}{\Omega_N}
\newcommand{\OmK}{\Omega_K}
\newcommand{\Th}{\Theta}
\allowdisplaybreaks[1]
\title[Nine series of Sun for $1/\pi$]{Nine series of Sun for $1/\pi$ with squares of trinomial coefficients}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address[V.~Men\dj{}u\v{s}i\'c]{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address[S.~Pineda Montoya]{Independent researcher, Medell\'in, Colombia}
\email[S.~Pineda Montoya]{sapinedamoscience@gmail.com}
\date{25 December 2026}
\begin{document}
\begin{abstract}
Among the series for $1/\pi$ conjectured by Z.-W.~Sun there are seven whose summands contain a central binomial coefficient and the square of a generalized central trinomial coefficient, and each of them has a companion with a weight of degree five. Five of the seven were proved by Zudilin with a modular parametrisation of level~$7$. We give complete proofs of the remaining two, labelled (VII2) and (VII7), and of all seven companions. For (VII2) and (VII7) the sum is the integral of a rational $2$-form over a torus on a double plane branched along five lines; the form is an exact form plus logarithmic forms attached to curves over which the double plane splits, and the integral of such a logarithmic form is an integer multiple of an explicit algebraic number. For (VII2) two conics suffice. For (VII7) the two identities needed are taken from a public collection of notes on Sun's series; they involve a conic and a sextic curve that does not meet the torus. The companions of (VII2) and (VII7) follow from identities of the same kind. Those of the five series of Zudilin are deduced from his results in a holonomic system of rank four, in which his satellite identity is proved again. All computations are exact and are carried out by a program in the code archive of the paper.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}\label{s:intro}
For integers $b$ and $c$ the generalized central trinomial coefficient $T_n(b,c)$ is the coefficient of $X^n$ in $(X^2+bX+c)^n$. Among the series for $1/\pi$ that Z.-W.~Sun discovered numerically in 2011 there are seven of the shape
\begin{equation}\label{eq:shape}
\sum_{n=0}^{\infty}V(n)\binom{2n}{n}\frac{T_n(b,c)^2}{m^n}=\frac{C}{\pi}
\end{equation}
with a linear polynomial $V$; they form Conjecture~VII of \cite{Sun14,SunList} and are labelled (VII1)--(VII7). Ten years later Sun found that each of them has a companion with the same parameters $(b,c,m)$ in which $V$ is $n^3$ times a quadratic polynomial; these are the series (VII1S)--(VII7S) of \cite[Conjecture~7.7]{Sun21}. Zudilin \cite{Zud14} proved (VII1) and (VII3)--(VII6). The results below are complete proofs of the two remaining series and of the seven companions.

\subsection{The theorems}\label{ss:results}
The first theorem contains the series (VII2) and (VII7); the second and the third one contain the companions.

\begin{mainthm}[The series (VII2) and (VII7)]\label{t:A}
One has
\begin{align}
\sum_{n=0}^{\infty}\frac{24n+5}{28^{2n}}\binom{2n}{n}T_n(4,9)^2&=\frac{49\,(\sqrt3+\sqrt6)}{9\pi},\label{eq:VII2}\\
\sum_{n=0}^{\infty}\frac{2\,800\,512\,n+435\,257}{434^{2n}}\binom{2n}{n}T_n(73,576)^2&=\frac{10\,406\,669}{2\sqrt6\,\pi}.\label{eq:VII7}
\end{align}
\end{mainthm}

\begin{mainthm}[The companions of (VII2) and (VII7)]\label{t:B}
One has
\begin{multline}\label{eq:VII2S}
\sum_{n=0}^{\infty}\frac{n^3\,(761\,948\,702\,208\,n^2-4\,717\,770\,389\,584\,n+2\,473\,620\,838\,841)}{28^{2n}}\binom{2n}{n}T_n(4,9)^2\\
=-\frac{49\,(1\,744\,223\,791\,168\sqrt3+307\,854\,304\,805\sqrt6)}{46\,656\,\pi}
\end{multline}
and
\begin{multline}\label{eq:VII7S}
\sum_{n=0}^{\infty}\frac{n^3\,(a_5n^2+a_4n+a_3)}{434^{2n}}\binom{2n}{n}T_n(73,576)^2\\
=-\frac{1\,941\,824\,970\,252\,133\,568\,742\,562\,638\,158\,781\,654\,482\,433\,600\,879\,227\,\sqrt6}{28\,311\,552\;\pi},
\end{multline}
where
\begin{equation}\label{eq:V7S}
\begin{aligned}
a_5&=8\,486\,970\,607\,342\,072\,180\,410\,168\,982\,128\,577\,900\,986\,728\,448,\\
a_4&=-33\,680\,299\,486\,772\,296\,440\,807\,451\,280\,403\,962\,121\,626\,343\,552,\\
a_3&=17\,329\,177\,465\,492\,357\,868\,335\,964\,242\,267\,514\,081\,171\,615\,873.
\end{aligned}
\end{equation}
\end{mainthm}

\begin{mainthm}[The companions of the five series of Zudilin]\label{t:C}
For each of the five rows of Table~\textup{\ref{tab:C}},
\begin{equation}\label{eq:thmC}
\sum_{n=0}^{\infty}n^3\,\bigl(a_5n^2+a_4n+a_3\bigr)\binom{2n}{n}\frac{T_n(b,c)^2}{m^n}=\frac{C}{\pi}.
\end{equation}
\end{mainthm}

\begin{table}[!htb]
\centering
\caption{The series (VII1S) and (VII3S)--(VII6S) of \cite[Conjecture~7.7]{Sun21}. For each series the first line contains the parameters and the polynomial $a_5n^2+a_4n+a_3$, and the second line the constant $C$.}\label{tab:C}
\smallskip
\footnotesize\setlength{\tabcolsep}{9pt}\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lccr@{}}
\toprule
label&$(b,c)$&$m$&$a_5n^2+a_4n+a_3$\quad and\quad $C$\\
\midrule
(VII1S)&$(6,2)$&$450$&\begin{tabular}{@{}r@{}}$1\,717\,562\,453\,635\,471\,595\,698\,n^2$\\$-20\,741\,022\,469\,043\,431\,508\,721\,n$\\$+29\,930\,651\,775\,020\,896\,516\,895$\end{tabular}\\
&\multicolumn{3}{r@{}}{$C=-\dfrac{1\,525\,516\,918\,799\,600\,750\,400}{7}$}\\[3pt]
\addlinespace[4pt]
(VII3S)&$(5,1)$&$22^2$&\begin{tabular}{@{}r@{}}$25\,818\,737\,554\,793\,894\,400\,n^2$\\$-148\,156\,855\,009\,332\,208\,624\,n$\\$+136\,699\,546\,718\,553\,502\,681$\end{tabular}\\
&\multicolumn{3}{r@{}}{$C=-\dfrac{861\,143\,519\,145\,937\,597\,955\sqrt{7}}{1\,536}$}\\[3pt]
\addlinespace[4pt]
(VII4S)&$(7,1)$&$46^2$&\begin{tabular}{@{}r@{}}$60\,405\,940\,502\,779\,625\,588\,736\,n^2$\\$-194\,226\,790\,034\,061\,510\,982\,928\,n$\\$+113\,445\,302\,068\,806\,184\,048\,447$\end{tabular}\\
&\multicolumn{3}{r@{}}{$C=-\dfrac{675\,829\,671\,880\,947\,233\,751\,995\,193\sqrt{7}}{2\,458\,624}$}\\[3pt]
\addlinespace[4pt]
(VII5S)&$(3,-3)$&$-108$&\begin{tabular}{@{}r@{}}$23\,575\,340\,288\,n^2$\\$-30\,724\,817\,208\,n$\\$+70\,092\,391\,411$\end{tabular}\\
&\multicolumn{3}{r@{}}{$C=\dfrac{83\,673\,484\,461\sqrt{7}}{512}$}\\[3pt]
\addlinespace[4pt]
(VII6S)&$(171,-171)$&$-5177196$&\begin{tabular}{@{}r@{}}$10\,084\,570\,997\,509\,032\,944\,421\,348\,793\,965\,204\,251\,648\,n^2$\\$-19\,349\,061\,584\,246\,199\,246\,547\,660\,635\,419\,016\,030\,648\,n$\\$+10\,272\,620\,865\,354\,618\,637\,287\,798\,800\,250\,376\,143\,247$\end{tabular}\\
&\multicolumn{3}{r@{}}{$C=\dfrac{3\,506\,889\,487\,729\,535\,368\,666\,818\,898\,433\,157\,048\,375\sqrt{7}}{1\,024}$}\\[3pt]
\bottomrule
\end{tabular}
\end{table}

Together with the five series proved in \cite{Zud14}, Theorem~\ref{t:A} completes Conjecture~VII of \cite{Sun14}, and Theorems~\ref{t:B} and~\ref{t:C} are the seven identities of \cite[Conjecture~7.7]{Sun21}. All series converge geometrically: by \eqref{eq:CT} below, $|T_n(b,r^2)|\le(|b|+2|r|)^n$, so that the ratio is at most $25/49$ for the parameters $(4,9,28^2)$ and $(121/217)^2$ for $(73,576,434^2)$; for the five series of Theorem~\ref{t:C} see Lemma~\ref{l:domain}.

\subsection{Earlier work}\label{ss:earlier}
The following paragraphs record the sources of the conjectures and the results on them that are known to the authors.

\emph{The conjectures.} According to \cite[Section~4]{SunList}, the series (VII1)--(VII6) were found on 3--5 October 2011 and (VII7) on 13 October 2011; they are stated in \cite[Conjecture~VII]{Sun14}. The seven companions appear in \cite[Section~7]{Sun21} among many companions ``of type S'' of earlier series.

\emph{The generating function.} Since $T_n(b,c)=(b^2-4c)^{n/2}P_n\bigl(b/\sqrt{b^2-4c}\bigr)$ with the Legendre polynomial $P_n$, the series \eqref{eq:shape} are values of the function $\sum_n\binom{2n}nP_n(y)^2z^n$ and of its derivative in $z$. Zudilin \cite{Zud14} showed that on the curve $z=x/(1+x)^2$, where $x=(y^2-1)/4$, this function is the pull-back of a series with a modular parametrisation of level~$7$ due to Cooper \cite{Coo12}, stated a ``satellite identity'' on this curve, and deduced (VII1) and (VII3)--(VII6). The parameters of (VII2) and (VII7) are listed in \cite[Table~1]{Zud14} without a modular interpretation; the two points do not lie on the curve. Van~Hoeij, van~Straten and Zudilin \cite{vHvSZ25} found a system of two partial differential equations of rank four for the generating function and wrote this function as a product of two periods of curves of genus two with real multiplication by $\sqrt2$; each period satisfies a differential equation of order two whose monodromy group is dense in $\mathrm{SL}_2(\R)$ \cite[Theorems~1,~3 and~4]{vHvSZ25}. No series for $1/\pi$ is evaluated there, and in a talk of May~2026 Sun presents (VII2) and (VII7) as unsolved \cite{SunTalk}.

\emph{Recent notes.} The public repository \cite{Atlas} is a collection of series for $1/\pi$ with notes written in Chinese; it does not name an author, and its notes were added between 20 and 23 December 2026. The note \texttt{sun\_vii7\_square\_zh.md} contains a complete proof of (VII7): two divergences are integrated over a square in the real plane, and the value of the sum is the flux through one corner of the square. Further notes of the collection treat (VII2) and (VII1), (VII3)--(VII6) in a similar way, and the note \texttt{sun\_primed\_S\_zh.md} states that the series of \cite[Conjectures~7.1--7.9]{Sun21}, with four corrections, follow from the linear ones by an extension of the same construction, for which it lists additional curves at the points of (VII2) and (VII7); Conjecture~7.7 consists of the seven companions. We have read the notes on (VII7) and on the companions in full; of the other notes we know the statements and the outline of the method. These notes are not refereed.

\emph{Relation to these sources.} The proofs given below are self-contained, except for the five evaluations of \cite{Zud14} used in Theorem~\ref{t:C}. With \cite{Atlas} they share one idea: curves along which the polynomial under a square root is a constant multiple of a square. For (VII2) the two curves used below are conics in the coordinates $x,y$, whereas the note in \cite{Atlas} uses a line and a quartic in symmetric coordinates. For (VII7) the proof of Section~\ref{s:VII7} is the proof of the note \texttt{sun\_vii7\_square\_zh.md} of \cite{Atlas}, transported from the real square to the torus: the symmetric coordinates of the second chart at this point, the polynomial $\Th$ of \eqref{eq:PiTh}, the splitting of the weight into two parts, and the two identities of Lemma~\ref{l:cert7}, with their sextic curve and their polynomials, are taken from that note, and no priority is claimed for this evaluation; we were not able to replace them by identities with curves of lower degree (Remark~\ref{r:conics}), and our program verifies them again. What differs is the evaluation of the contributions: the integral is taken over a closed torus, the form attached to the sextic is exact on the torus, and the contribution of a splitting curve is an integer multiple of an explicit number by a topological lemma (Lemma~\ref{l:quant}), with no analysis of corners. This method was used by the authors for Sun's series of types~IX and~X in \cite{MP3}; the statements needed are proved again in Section~\ref{s:forms} in the form required here. The companions are obtained from exact identities for the weights of degree five (Theorem~\ref{t:B}) and from an integrable connection of rank four (Theorem~\ref{t:C}); their statements are announced in the note \texttt{sun\_primed\_S\_zh.md}, which the proofs given here do not use.

\subsection{Method of proof}\label{ss:method}
The proof of Theorems~\ref{t:A} and~\ref{t:B} has four steps, and the proof of Theorem~\ref{t:C} is independent of them; Figure~\ref{fig:dep} shows how the statements depend on each other.

\emph{Step 1: a torus on a double plane.} Let $c=r^2$ and $e=m/4$. The square $T_n(b,r^2)^2$ is the constant term of $y^n$, where $y=x(t)x(s)$ and $x(t)=b+r(t+t^{-1})$, so that the sum of $\binom{2n}nT_n(b,r^2)^2/m^n$ is the constant term of $(1-y/e)^{-1/2}$. In the coordinates $x=x(t)$ and $y$ this constant term is the integral of the $2$-form $\Om=\dd x\wedge\dd y/W$ over a torus $\Gamma$, where $W^2=P(x,y)$ is a product of five linear forms; a polynomial weight $V(n)$ multiplies $\Om$ by a rational function $R_V$ of $y$ (Lemmas~\ref{l:torus} and~\ref{l:integral}).

\emph{Step 2: two kinds of forms with known integrals.} An exact form $\dd\bigl((A\,\dd x+B\,\dd y)/W\bigr)$ has integral zero. If $C=0$ is a curve on which $P$ is $\kappa$ times the square of a polynomial $h$, then the form $\dd\bigl((h/W)\,\dd C/C\bigr)$ is smooth on $\Gamma$, and its integral is $-4\pi\ii\,\kappa^{-1/2}$ times an integer; if $C$ is a conic, the integer has absolute value at most $64$ (Lemmas~\ref{l:exact}, \ref{l:quant} and~\ref{l:bezout}).

\emph{Step 3: identities between rational functions.} For the plane of (VII2) there are two such conics, with $\kappa\in3\,\Q^{2}$ and $\kappa\in6\,\Q^{2}$, and the form $R_V\Om$ of each of the two weights is a combination of their logarithmic forms and of an exact form (Lemma~\ref{l:ident2}). For the plane of (VII7) we pass to coordinates $u,v$ that are symmetric in $t$ and $s$. In these coordinates the line $u+v=0$ is a splitting curve, and $R_V\Om$ is a combination of its logarithmic form, of an exact form with polynomial coefficients and of an exact form with poles along a sextic curve which has no point on $\Gamma$ (Lemmas~\ref{l:chart2} and~\ref{l:cert7}). For the weight of degree five a splitting parabola relates the series to the linear one (Lemma~\ref{l:par7}).

\emph{Step 4: the integers.} The sums are now integer combinations of explicit algebraic numbers divided by $\pi$, and the integers are determined by numerical evaluations with explicit error bounds. For (VII2) there are two integers attached to the incommensurable numbers $\sqrt3$ and $\sqrt6$; they are separated by the bound $64$ and by the fact that the norm of a non-zero element of $\Z[\sqrt2]$ is a non-zero integer (Lemma~\ref{l:integers}).

\emph{Theorem~\ref{t:C}.} The generating function $H(x,z)$ of the squares of Legendre polynomials satisfies the system of rank four of \cite{vHvSZ25}; we write it as an integrable connection with explicit matrices (Lemmas~\ref{l:rel} and~\ref{l:conn}). On Zudilin's curve the satellite identity is the statement that a certain row vector is an eigenvector of this connection (Proposition~\ref{p:sat}). At each of the five points, which are rational, the row of the weight of degree five is a rational combination of the row of the linear weight and of the satellite row.

\begin{figure}[ht]
\centering
\includegraphics[width=0.97\textwidth]{figures/dependencies.pdf}
\caption{Dependencies between the statements. Boxes with a grey background are taken from the literature or from \cite{Atlas}; dashed boxes are finite computations in exact arithmetic.}\label{fig:dep}
\end{figure}

\subsection{Organisation and conventions}\label{ss:org}
Section~\ref{s:forms} contains Step~2 for an arbitrary system of coordinates near the torus, and Section~\ref{s:plane} contains Step~1. Section~\ref{s:VII2} proves \eqref{eq:VII2} and \eqref{eq:VII2S}, and Section~\ref{s:VII7} proves \eqref{eq:VII7} and \eqref{eq:VII7S}. Section~\ref{s:system} treats the system of rank four and proves Theorem~\ref{t:C}. Section~\ref{s:remarks} contains remarks on the curve through the points of (VII2) and (VII7), and Section~\ref{s:code} describes the programs.

Throughout, $n$ is the summation index, $\sqrt{\,\cdot\,}$ of a positive number is positive, and the letters $t,s$ denote the coordinates of $(\C^*)^2$. The words ``verified by the program'' refer to the package described in Section~\ref{s:code}; these verifications are computations with polynomials and rational functions with rational coefficients, or with exact rational enclosures of real numbers.

\section{Differential forms on a torus}\label{s:forms}
This section contains the two kinds of differential forms whose integrals over a torus are known. Nothing is assumed about the origin of the coordinates, so that the statements apply to the two systems of coordinates used later.

\subsection{Charts}\label{ss:charts}
Let $R>0$ and let
\[
\Gamma=\Gamma_R=\{(t,s)\in\C^2:\ |t|=|s|=R\},
\]
oriented by $\dd(\arg t)\wedge\dd(\arg s)$. A \emph{chart} near $\Gamma$ consists of two holomorphic functions $x_1,x_2$ on a connected open neighbourhood $\cN$ of $\Gamma$ in $(\C^*)^2$ such that $\dd x_1\wedge\dd x_2$ has no zeros on $\cN$, of a polynomial $P\in\Q[X_1,X_2]$, and of a holomorphic function $W$ on $\cN$ without zeros such that $W^2=P(x_1,x_2)$. We put
\begin{equation}\label{eq:Om}
\Om=\frac{\dd x_1\wedge\dd x_2}{W},
\end{equation}
a holomorphic $2$-form on $\cN$ without zeros. Polynomials and rational functions in $X_1,X_2$ are regarded as functions on $\cN$ through $x_1,x_2$. A rational function is called \emph{regular near $\Gamma$} if it is a quotient of two polynomials whose denominator has no zeros on $\Gamma$; after shrinking $\cN$ it is then holomorphic on $\cN$. For rational functions $\varphi,\psi$ the subscripts $1,2$ denote the partial derivatives, and
\[
[\varphi,\psi]=\varphi_1\psi_2-\varphi_2\psi_1,\qquad\text{so that}\qquad \dd\varphi\wedge\dd\psi=[\varphi,\psi]\;\dd x_1\wedge\dd x_2 .
\]
Since $x_1,x_2$ are local coordinates on $\cN$, the equation $W^2=P$ gives
\begin{equation}\label{eq:dW}
\dd W=\frac{P_1\,\dd x_1+P_2\,\dd x_2}{2W}.
\end{equation}
A chart is fixed in the rest of this section.

\subsection{Exact forms}\label{ss:exact}
The first kind of forms with known integrals are the exact ones. For rational functions $A$, $B$ let
\begin{equation}\label{eq:E}
E(A,B)=2P\,(B_1-A_2)+A\,P_2-B\,P_1 .
\end{equation}

\begin{lemma}[Exact forms]\label{l:exact}
Let $A$, $B$ be rational functions that are regular near $\Gamma$. Then $\theta=(A\,\dd x_1+B\,\dd x_2)/W$ is a holomorphic $1$-form near $\Gamma$, and
\begin{equation}\label{eq:exact}
2P\;\dd\theta=E(A,B)\,\Om,\qquad\int_\Gamma\dd\theta=0 .
\end{equation}
\end{lemma}
\begin{proof}
The form is holomorphic because $W$ has no zeros. By \eqref{eq:dW}, $\dd(1/W)=-(P_1\,\dd x_1+P_2\,\dd x_2)/(2PW)$, hence
\begin{align*}
\dd\theta&=\frac{(B_1-A_2)\,\dd x_1\wedge\dd x_2}{W}-\frac{(P_1\,\dd x_1+P_2\,\dd x_2)\wedge(A\,\dd x_1+B\,\dd x_2)}{2P\,W}\\
&=\Bigl(B_1-A_2-\frac{BP_1-AP_2}{2P}\Bigr)\Om ,
\end{align*}
which is the first statement. The second one is Stokes' theorem on the closed surface $\Gamma$.
\end{proof}

\subsection{Splitting curves}\label{ss:quant}
The second kind of forms comes from curves over which the double cover $w^2=P(X_1,X_2)$ of the plane splits into two components.

\begin{definition}[Splitting curve]\label{d:split}
A \emph{splitting curve} is a triple $(C,h,\kappa)$ consisting of a non-constant polynomial $C\in\Q[X_1,X_2]$, a polynomial $h\in\Q[X_1,X_2]$ and a rational number $\kappa\ne0$ such that $C$ divides $P-\kappa h^2$ in $\Q[X_1,X_2]$. We put
\begin{equation}\label{eq:Q}
Q(C,h)=\frac{2P\,[h,C]-h\,[P,C]}{C}.
\end{equation}
\end{definition}

If $P-\kappa h^2=CM$ with a polynomial $M$, then $[P,C]=2\kappa h\,[h,C]+C\,[M,C]$, because the bracket is a derivation in its first argument and $[C,C]=0$. Therefore $2P[h,C]-h[P,C]=2CM[h,C]-hC[M,C]$, and
\begin{equation}\label{eq:Qpoly}
Q(C,h)=2M\,[h,C]-h\,[M,C]
\end{equation}
is a polynomial.

\begin{lemma}[Quantisation]\label{l:quant}
Let $(C,h,\kappa)$ be a splitting curve, let $\rho\in\C$ be a square root of $1/\kappa$, and $f=h/W$. The set of zeros of $C$ on $\Gamma$ is nowhere dense in $\Gamma$, and on its complement the $1$-form $\omega=f\,\dd C/C$ satisfies
\begin{equation}\label{eq:dbeta}
2P\;\dd\omega=Q(C,h)\,\Om .
\end{equation}
Thus $\dd\omega$ extends to a smooth $2$-form on $\Gamma$, again denoted by $\dd\omega$, and
\begin{equation}\label{eq:quant}
-\frac{1}{4\pi\ii}\int_\Gamma\dd\omega=\rho\,k\qquad\text{with an integer }k .
\end{equation}
\end{lemma}
\begin{proof}
The map $(x_1,x_2)\colon\cN\to\C^2$ is open, so the holomorphic function $C(x_1,x_2)$ on the connected set $\cN$ is not identically zero. If it vanished on a non-empty open subset of $\Gamma$, all its derivatives along $\Gamma$ would vanish at a point; since $\Gamma$ is totally real of dimension two, all its complex derivatives would vanish there, and the function would be zero on $\cN$. Hence the set $\{C=0\}\cap\Gamma$ is nowhere dense.

On its complement, $\dd\omega=\dd f\wedge\dd C/C$, and $\dd f=\dd h/W-h\,\dd P/(2PW)$ by \eqref{eq:dW}. Hence
\[
\dd\omega=\frac{2P\,\dd h\wedge\dd C-h\,\dd P\wedge\dd C}{2P\,C\,W}=\frac{2P[h,C]-h[P,C]}{2P\,C}\;\Om ,
\]
which is \eqref{eq:dbeta}. Since $Q(C,h)$ is a polynomial and $P$ has no zeros on $\cN$, the form $Q(C,h)\Om/(2P)$ is smooth on $\Gamma$.

To compute the integral, write $P-\kappa h^2=CM$. Then
\begin{equation}\label{eq:fCL}
f^2-\rho^2=\frac{\kappa h^2-P}{\kappa P}=C\,L,\qquad L=-\frac{M}{\kappa P},
\end{equation}
with a smooth function $L$ on $\Gamma$; in particular $f=\rho$ or $f=-\rho$ at every zero of $C$. Consider the smooth real function $\phi=|f-\rho|^2$ on $\Gamma$. By Sard's theorem \cite[\S2]{Mil65} it has a regular value $\varepsilon$ with $0<\varepsilon<4|\rho|^2$. The sets $U=\{\phi\le\varepsilon\}$ and $U'=\{\phi\ge\varepsilon\}$ are then compact surfaces with the common boundary $\{\phi=\varepsilon\}$, a finite union of circles \cite[\S2, Lemma~3]{Mil65}, with opposite boundary orientations. At a zero of $C$ the value of $\phi$ is $0$ or $4|\rho|^2$, so $C$ has no zero on $\partial U$. On $U$ one has $|f+\rho|\ge2|\rho|-\sqrt\varepsilon>0$, and on $U'$ one has $f\ne\rho$. By \eqref{eq:fCL}, on the complement of the zeros of $C$,
\[
\omega_+:=(f-\rho)\,\frac{\dd C}{C}=\frac{L}{f+\rho}\,\dd C,\qquad
\omega_-:=(f+\rho)\,\frac{\dd C}{C}=\frac{L}{f-\rho}\,\dd C .
\]
The first expression on the right is a smooth $1$-form on a neighbourhood of $U$, the second one on a neighbourhood of $U'$. Since $\dd(\dd C/C)=0$, one has $\dd\omega_+=\dd\omega=\dd\omega_-$ where $C\ne0$, hence, by density, wherever both sides are defined as smooth forms. Stokes' theorem on $U$ and on $U'$ gives
\[
\int_\Gamma\dd\omega=\int_U\dd\omega_++\int_{U'}\dd\omega_-=\int_{\partial U}(\omega_+-\omega_-)=-2\rho\int_{\partial U}\frac{\dd C}{C}=-4\pi\ii\,\rho\,k ,
\]
where $k$ is the sum of the winding numbers of $C$ about $0$ along the circles of $\partial U$, an integer. If $\partial U$ is empty, then $k=0$.
\end{proof}

The integer $k$ depends on the splitting curve, on the choice of $\rho$ and on the torus. The proof uses no information on the zeros of $C$ on $\Gamma$, which may be degenerate. The next lemma bounds $k$ in the situation of Section~\ref{s:VII2}.

\begin{lemma}[A bound for the integer]\label{l:bezout}
In the situation of Lemma~\textup{\ref{l:quant}}, suppose that the function $C(x_1,x_2)$ is a Laurent polynomial in $t$ and $s$ all of whose monomials $t^is^j$ satisfy $|i|\le2$ and $|j|\le2$. Then $|k|\le64$ in \eqref{eq:quant}.
\end{lemma}
\begin{proof}
We keep the notation of the previous proof and may assume that $\partial U$ is not empty. Regard $C$ as a smooth map $\Gamma\to\C=\R^2$. By Sard's theorem there is a regular value $\delta$ of this map with $|\delta|<\min_{\partial U}|C|$. For $0\le\vartheta\le1$ the function $C-\vartheta\delta$ has no zero on $\partial U$, so $k$ is also the winding number of $F=C-\delta$ along $\partial U$. The zeros of $F$ on $\Gamma$ are regular points of the map $C$; they are isolated, hence finite in number, and none lies on $\partial U$. Removing small discs around the zeros of $F$ in $U$ and applying Stokes' theorem to the closed form $\dd F/F$ on the rest of $U$ shows that $2\pi\ii\,k$ is the sum of the integrals of $\dd F/F$ over small circles around these zeros; each of these integrals is $\pm2\pi\ii$, because $F$ is a local diffeomorphism at a regular point. Hence $|k|$ is at most the number of zeros of $F$ on $\Gamma$.

The Laurent polynomial $F$ has its exponents in $[-2,2]^2$. The same holds for $F^{\#}(t,s)=\overline{F(R^2/\bar t,\,R^2/\bar s)}$, and $F^{\#}=\overline F$ on $\Gamma$. At a zero $p\in\Gamma$ of $F$ the restriction of $\dd F\wedge\dd F^{\#}$ to the tangent plane of $\Gamma$ is $-2\ii\;\dd(\operatorname{Re}F)\wedge\dd(\operatorname{Im}F)\ne0$. Hence the holomorphic $2$-form $\dd F\wedge\dd F^{\#}$ does not vanish at $p$, and the same holds for the polynomials $F_1=t^2s^2F$ and $F_2=t^2s^2F^{\#}$, of total degree at most eight. Let $F_0$ be a greatest common divisor of $F_1$ and $F_2$. If $F_0(p)=0$, then $\dd F_1$ and $\dd F_2$ would both be multiples of $\dd F_0$ at $p$, which is impossible; so $p$ is a common zero of the coprime polynomials $F_1/F_0$ and $F_2/F_0$. By B\'ezout's theorem \cite[Section~5.3]{Ful89} these have at most $8\cdot8=64$ common zeros.
\end{proof}

\subsection{The principle}\label{ss:principle}
The two kinds of forms are combined as follows.

\begin{proposition}[Integrals from identities]\label{p:principle}
Let $(C_i,h_i,\kappa_i)$, $1\le i\le J$, be splitting curves with square roots $\rho_i$ of $1/\kappa_i$ and integers $k_i$ as in \eqref{eq:quant}. Let $\varPhi$, $A$, $B$ be rational functions that are regular near $\Gamma$ and $c_1,\dots,c_J$ rational numbers such that
\begin{equation}\label{eq:ident}
2P\,\varPhi+E(A,B)+\sum_{i=1}^{J}c_i\,Q(C_i,h_i)=0
\end{equation}
in $\Q(X_1,X_2)$. Then
\begin{equation}\label{eq:value}
\int_\Gamma\varPhi\;\Om=4\pi\ii\,\sum_{i=1}^{J}c_i\,\rho_i\,k_i .
\end{equation}
\end{proposition}
\begin{proof}
Dividing \eqref{eq:ident} by $2P$ and multiplying by $\Om$ gives, by \eqref{eq:exact} and \eqref{eq:dbeta}, the identity $\varPhi\,\Om+\dd\theta+\sum_ic_i\,\dd\omega_i=0$ of smooth $2$-forms on $\Gamma$. Integration over $\Gamma$ and \eqref{eq:exact}, \eqref{eq:quant} give \eqref{eq:value}.
\end{proof}

When $A$ and $B$ are sought in a finite-dimensional space of rational functions, \eqref{eq:ident} is a finite system of linear equations over~$\Q$ for their coefficients and for the numbers $c_i$.

\section{A double plane and its periods}\label{s:plane}
This section sets up the integral representation of the sums. The parameters are general: $b$ and $r\ne0$ are integers and $m$ is a positive integer with
\begin{equation}\label{eq:hyp}
4\,(|b|+2|r|)^2<m .
\end{equation}
We put $c=r^2$, $e=m/4$ and
\begin{equation}\label{eq:S}
S[V]=\sum_{n=0}^{\infty}V(n)\binom{2n}{n}\frac{T_n(b,r^2)^2}{m^n}
\end{equation}
for a polynomial $V$.

\subsection{The torus and the first chart}\label{ss:torus}
For a Laurent polynomial or a convergent Laurent series $\varphi$ in $t$ and $s$ let $\CT\varphi$ be its constant term. Since $X^2+bX+r^2=X\,(b+r(X/r+r/X))$, one has
\begin{equation}\label{eq:CT}
T_n(b,r^2)=\CT x(t)^n,\qquad x(t)=b+r\,(t+t^{-1}),\qquad |T_n(b,r^2)|\le(|b|+2|r|)^n,
\end{equation}
the bound being the maximum of $|x(t)|^n$ on the unit circle. Let
\begin{equation}\label{eq:xy}
x=x(t),\qquad y=x(t)\,x(s),\qquad g=y-e,
\end{equation}
and
\begin{equation}\label{eq:P}
\alpha=b-2r,\qquad\beta=b+2r,\qquad P(x,y)=(x-\alpha)(x-\beta)(y-\alpha x)(y-\beta x)(y-e).
\end{equation}
The equation $w^2=P(x,y)$ defines a double plane branched along five lines.

\begin{lemma}[The torus]\label{l:torus}
There is a number $R_*>1$ such that the following holds for $1<R<R_*$. The torus $\Gamma_R$ has a neighbourhood $\cN$ which is a product of two annuli and on which $|y|<e$ and the functions $x$, $t^2-1$ and $s^2-1$ have no zeros. On $\cN$ the function
\begin{equation}\label{eq:W}
W=\ii\sqrt e\;r^2\,x\,(t-t^{-1})(s-s^{-1})\,(1-y/e)^{1/2},
\end{equation}
with the principal value of the square root, is holomorphic without zeros and satisfies $W^2=P(x,y)$. The functions $x,y$ with $P$ and $W$ form a chart near $\Gamma_R$, and
\begin{equation}\label{eq:Omts}
\Om=\frac{\dd x\wedge\dd y}{W}=\frac{1}{\ii\sqrt e\,(1-y/e)^{1/2}}\;\frac{\dd t}{t}\wedge\frac{\dd s}{s}.
\end{equation}
\end{lemma}
\begin{proof}
On $|t|=|s|=1$ one has $|y|\le(|b|+2|r|)^2<e$ by \eqref{eq:hyp}, and this persists on $\{R^{-1}\le|t|,|s|\le R\}$ for $R$ close to~$1$. The zeros of $x(t)$ are the roots of $rt^2+bt+r$, whose product is~$1$; they lie on the unit circle, or they are real of absolute values $\vartheta$ and $1/\vartheta$ with $\vartheta>1$. In both cases $x(t)\ne0$ for $1<|t|<R_*$ if $R_*$ is close enough to $1$. The points $t=\pm1$ and $s=\pm1$ do not lie on $\Gamma_R$. Hence $\cN$ can be chosen as stated. Since $(x-\alpha)(x-\beta)=(x-b)^2-4r^2=r^2(t-t^{-1})^2$ and likewise $(y-\alpha x)(y-\beta x)=x^2r^2(s-s^{-1})^2$, the square of \eqref{eq:W} is $-e\,r^4x^2(t-t^{-1})^2(s-s^{-1})^2(1-y/e)=P(x,y)$. Finally $\dd x=r(t-t^{-1})\,\dd t/t$ and $\dd y\equiv x\,r(s-s^{-1})\,\dd s/s$ modulo $\dd t$, so that $\dd x\wedge\dd y=r^2x\,(t-t^{-1})(s-s^{-1})\,\frac{\dd t}t\wedge\frac{\dd s}s$, which has no zeros on $\cN$ and gives \eqref{eq:Omts}.
\end{proof}

From now on $R\in(1,R_*)$ is fixed, $\Gamma=\Gamma_R$, and the chart of the lemma is called the \emph{first chart}. In Section~\ref{s:VII7} the number $R_*$ is decreased twice; this does not affect the statements made before, which hold for every $R\in(1,R_*)$. With the orientation of Section~\ref{ss:charts}, $\int_\Gamma\varphi\,\frac{\dd t}t\wedge\frac{\dd s}s=(2\pi\ii)^2\CT\varphi$ for every Laurent series $\varphi$ that converges uniformly on $\Gamma$. For a polynomial $V(n)=\sum_jv_jn^j$ let
\begin{equation}\label{eq:RV}
R_V=\sum_jv_jR_j,\qquad R_0=1,\qquad R_{j+1}=y\,\frac{\partial R_j}{\partial y}-\frac{y}{2g}\,R_j .
\end{equation}
By induction $g^jR_j$ is a polynomial in $y$, so $R_V$ is a rational function of $y$ whose denominator divides $g^{\deg V}$; for example $R_1=-y/(2g)$.

\begin{lemma}[Integral representation]\label{l:integral}
For every polynomial $V$ the series \eqref{eq:S} converges absolutely and
\begin{equation}\label{eq:integral}
S[V]=\frac{\sqrt e}{4\pi^2\,\ii}\int_\Gamma R_V\,\Om .
\end{equation}
\end{lemma}
\begin{proof}
Absolute convergence follows from \eqref{eq:CT}, \eqref{eq:hyp} and $\binom{2n}n\le4^n$. For $|y|<e$,
\[
(1-y/e)^{-1/2}=\sum_{n=0}^{\infty}\binom{2n}n\frac{y^n}{(4e)^n}=\sum_{n=0}^{\infty}\binom{2n}n\frac{y^n}{m^n}.
\]
The operator $y\,\partial/\partial y$ multiplies the $n$-th term by $n$, and $y\,\partial_y\bigl(R\,(1-y/e)^{-1/2}\bigr)=\bigl(y\,\partial_yR+\frac{y}{2(e-y)}R\bigr)(1-y/e)^{-1/2}$ for every rational function $R$ of $y$. By induction, $\sum_nn^j\binom{2n}ny^n/m^n=R_j\,(1-y/e)^{-1/2}$. These series converge uniformly on $\Gamma$, where $|y|$ is bounded by a constant less than $e$, and $\CT y^n=(\CT x(t)^n)^2=T_n(b,r^2)^2$. Therefore $\CT\bigl(R_V(1-y/e)^{-1/2}\bigr)=S[V]$, and by \eqref{eq:Omts}
\[
\int_\Gamma R_V\,\Om=\frac{(2\pi\ii)^2}{\ii\sqrt e}\,S[V]=\frac{4\pi^2\,\ii}{\sqrt e}\,S[V].\qedhere
\]
\end{proof}

\subsection{Sums from identities}\label{ss:sums}
In the first chart the exact forms needed for weights of higher degree have poles along the line $g=0$, which does not meet $\Gamma$. For polynomials $A$, $B$ in $x,y$ and an integer $\ell\ge0$ let
\begin{equation}\label{eq:El}
E_\ell(A,B)=2P\,(B_x-A_y)+A\,P_y-B\,P_x+\frac{2\ell P}{g}\,A ,
\end{equation}
a polynomial, because $g$ divides $P$; here the subscripts are partial derivatives. Since $g=y-e$ has the partial derivatives $g_x=0$ and $g_y=1$, one has $(B/g^\ell)_x=B_x/g^\ell$ and $(A/g^\ell)_y=A_y/g^\ell-\ell A/g^{\ell+1}$, and therefore, for the expression \eqref{eq:E},
\[
E\Bigl(\frac A{g^\ell},\frac B{g^\ell}\Bigr)=\frac{2P\,(B_x-A_y)+A\,P_y-B\,P_x}{g^\ell}+\frac{2\ell P\,A}{g^{\ell+1}}=\frac{E_\ell(A,B)}{g^\ell}.
\]

\begin{corollary}[Sums from polynomial identities]\label{c:sums}
Let $(C_i,h_i,\kappa_i)$, $1\le i\le J$, be splitting curves of the first chart, with $\rho_i$ and $k_i$ as in Lemma~\textup{\ref{l:quant}}. Let $V$ be a polynomial, $\ell\ge\max(\deg V-1,0)$ an integer, $A,B\in\Q[x,y]$ and $c_1,\dots,c_J\in\Q$ such that
\begin{equation}\label{eq:identl}
2P\,g^\ell\,R_V+E_\ell(A,B)+g^\ell\sum_{i=1}^{J}c_i\,Q(C_i,h_i)=0
\end{equation}
in $\Q[x,y]$. Then
\begin{equation}\label{eq:valuel}
\pi\,S[V]=\sqrt e\;\sum_{i=1}^{J}c_i\,\rho_i\,k_i .
\end{equation}
If $C_i$ has total degree at most two, then $|k_i|\le64$.
\end{corollary}
\begin{proof}
The rational functions $R_V$, $A/g^\ell$ and $B/g^\ell$ are regular near $\Gamma$, because $|y|<e$ there. Dividing \eqref{eq:identl} by $g^\ell$ gives \eqref{eq:ident} with $\varPhi=R_V$, and \eqref{eq:value} with \eqref{eq:integral} gives \eqref{eq:valuel}. Since $x$ has its exponents in $t$ in $[-1,1]$ and $y$ has its exponents in $t$ and in $s$ in $[-1,1]$, a polynomial of total degree at most two in $x,y$ is a Laurent polynomial with exponents in $[-2,2]^2$, and Lemma~\ref{l:bezout} applies.
\end{proof}

The same statement holds for a difference of two weights: by linearity, an identity \eqref{eq:identl} with $R_V-\lambda R_{V'}$ in place of $R_V$, where $\lambda\in\Q$, gives the value of $\pi S[V]-\lambda\,\pi S[V']$.

\section{The series (VII2) and its companion}\label{s:VII2}
In this section $(b,r,m)=(4,3,28^2)$, so that $\alpha=-2$, $\beta=10$, $e=196$, the hypothesis \eqref{eq:hyp} reads $400<784$, and
\[
P=(x+2)(x-10)(y+2x)(y-10x)(y-196),\qquad g=y-196 .
\]
The two weights are $V_0(n)=24n+5$ and $V_1(n)=n^3(761\,948\,702\,208\,n^2-4\,717\,770\,389\,584\,n+2\,473\,620\,838\,841)$.

\subsection{Two conics}\label{ss:conics}
The double plane splits over the following two conics.

\begin{lemma}[Two splitting conics]\label{l:conics}
Let
\begin{align*}
C_1&=4x^2-4xy+y^2+1184x-208y+3136,\\
13\,824\;h_1&=-y^3+2xy^2+436y^2-1720xy-50\,624y+260\,288x+702\,464,\\
C_2&=x^2+88x-6y+196,\\
36\;h_2&=y^2-12xy-224y+2352x+5488 .
\end{align*}
Then $(C_1,h_1,\kappa_1)$ and $(C_2,h_2,\kappa_2)$ are splitting curves of the first chart with
\[
\kappa_1=995\,328=576^2\cdot3,\qquad\kappa_2=7776=36^2\cdot6 .
\]
\end{lemma}
\begin{proof}
For $C_2$ this can be seen directly: on the parabola $6y=x^2+88x+196$ one has $6(y-10x)=(x+14)^2$, $6(y+2x)=(x+2)(x+98)$ and $6(y-196)=(x-10)(x+98)$, so that $216\,P=\bigl((x+2)(x-10)(x+14)(x+98)\bigr)^2$, and $36^2\,h_2=(x+2)(x-10)(x+14)(x+98)$ on the parabola. In general the divisibility of $P-\kappa_ih_i^2$ by $C_i$ is a polynomial division, which is carried out by the program.
\end{proof}

Geometrically, the conic $C_1=0$ is tangent to the lines $x=10$ and $y=10x$ and to the line at infinity, and passes through the three intersection points $(-2,4)$, $(-2,196)$, $(-98,196)$ of the lines $x=-2$, $y=-2x$, $y=196$; the parabola $C_2=0$ passes through $(10,196)$, $(-2,4)$ and $(-98,196)$ and is tangent to the line $y=10x$. In both cases the restriction of $P$ to the conic vanishes to even order at every point, which is why the double plane splits.

\subsection{Two polynomial identities}\label{ss:ident2}
The forms of the two weights are combinations of the two logarithmic forms and of exact forms.

\begin{lemma}[Identities for $V_0$ and $V_1$]\label{l:ident2}
\begin{enumerate}
\item[(a)] The identity \eqref{eq:identl} holds for $V=V_0$ with $\ell=0$, the two splitting curves of Lemma~\textup{\ref{l:conics}}, $(c_1,c_2)=(-672,\,84)$ and
\[
A=\frac{7y^2}{36}-\frac{455y}{9}+\frac{64\,288}{9},\qquad B=-\frac{112x}{3}-\frac{7y^2}{72}+\frac{539y}{18}-\frac{16\,856}{9}.
\]
\item[(b)] The identity \eqref{eq:identl} holds for $V=V_1$ with $\ell=4$, the same two splitting curves,
\[
(c_1,c_2)=\Bigl(\frac{6\,104\,783\,269\,088}{27},\ -\frac{2\,154\,980\,133\,635}{432}\Bigr)
\]
and the two polynomials $A$, $B$, of total degree at most six, that are listed in Appendix~\ref{s:appendix}.
\end{enumerate}
In both cases the numbers $c_1$ and $c_2$ are uniquely determined by the existence of polynomials $A$ and $B$ of total degree at most two, respectively six.
\end{lemma}
\begin{proof}
Both statements are identities between polynomials in $x$ and $y$ with rational coefficients, in which every term is given explicitly: the polynomial $P$ and $g=y-e$ of the first chart, the rational function $R_V$ of the weight, the expression $E_\ell(A,B)$ of \eqref{eq:El} and the two polynomials $Q(C_i,h_i)$ of the splitting curves. For part (a) the polynomials $A$ and $B$ are displayed above, for part (b) in Appendix~\ref{s:appendix}. The identities are verified by expanding both sides, which the program of Section~\ref{s:code} does in exact arithmetic.

The polynomials were found, and the uniqueness is proved, as follows. For polynomials $A$ and $B$ of total degree at most $d$ the identity \eqref{eq:identl} is a system of linear equations for their coefficients and for $c_1$, $c_2$. The program brings its matrix to reduced row echelon form over $\Q$ for $d=2$, respectively $d=6$, with the unknowns $c_1,c_2$ in the last columns. The system is solvable, and the columns of $c_1$ and $c_2$ contain pivots; hence these two unknowns have the same value in all solutions.
\end{proof}

\subsection{The integers and the proofs}\label{ss:proofAB}
Let $\rho_1=1/(576\sqrt3)$ and $\rho_2=1/(36\sqrt6)$, and let $k_1$, $k_2$ be the integers \eqref{eq:quant} of the two conics. By Corollary~\ref{c:sums}, Lemma~\ref{l:ident2}\,(a) and $\sqrt e=14$,
\begin{equation}\label{eq:piS0}
\pi\,S[V_0]=14\Bigl(\frac{-672\,k_1}{576\sqrt3}+\frac{84\,k_2}{36\sqrt6}\Bigr)=\frac{49}{9}\,\bigl(-k_1\sqrt3+k_2\sqrt6\bigr).
\end{equation}
It remains to determine the two integers.

\begin{lemma}[The integers]\label{l:integers}
One has $k_1=-1$ and $k_2=1$.
\end{lemma}
\begin{proof}
By \eqref{eq:piS0}, the number $\varDelta:=9\pi S[V_0]/(49\sqrt3)-1-\sqrt2$ equals $(-k_1-1)+(k_2-1)\sqrt2$, an element of $\Z[\sqrt2]$. Its conjugate $\varDelta'=(-k_1-1)-(k_2-1)\sqrt2$ satisfies $|\varDelta'|\le65\,(1+\sqrt2)<160$ by Corollary~\ref{c:sums}. On the other hand $|\varDelta|<10^{-8}$: the terms of $S[V_0]$ are positive, the sum of the terms with $n>N$ is at most $\sum_{n>N}(24n+5)(25/49)^n$ by \eqref{eq:CT}, and the program encloses the partial sum with $N=120$, the number $\pi$ (by Machin's formula $\pi=16\arctan\frac15-4\arctan\frac1{239}$ and the alternating series of the arctangent) and the numbers $\sqrt2$, $\sqrt3$ between rational numbers; the resulting enclosure of $\varDelta$ lies in $(-10^{-8},10^{-8})$. Hence the integer $\varDelta\varDelta'=(k_1+1)^2-2\,(k_2-1)^2$ has absolute value less than~$1$, so it is zero. Since $\sqrt2$ is irrational, $k_1=-1$ and $k_2=1$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:VII2} and \eqref{eq:VII2S}]
The identity \eqref{eq:VII2} is \eqref{eq:piS0} with $(k_1,k_2)=(-1,1)$. For \eqref{eq:VII2S}, Corollary~\ref{c:sums} and Lemma~\ref{l:ident2}\,(b) give, with the same integers,
\begin{align*}
\pi\,S[V_1]&=14\Bigl(-\frac{6\,104\,783\,269\,088}{27\cdot576\sqrt3}-\frac{2\,154\,980\,133\,635}{432\cdot36\sqrt6}\Bigr)\\
&=-\frac{49\,(1\,744\,223\,791\,168\sqrt3+307\,854\,304\,805\sqrt6)}{46\,656},
\end{align*}
because $14\cdot6\,104\,783\,269\,088/(27\cdot576\cdot3)=49\cdot1\,744\,223\,791\,168/46\,656$ and $14\cdot2\,154\,980\,133\,635/(432\cdot36\cdot6)=49\cdot307\,854\,304\,805/46\,656$.
\end{proof}

The parabola $C_2$ alone already relates the two series: the identity \eqref{eq:identl} holds for $R_{V_1}+\frac{27\,253\,496\,737}{81}R_{V_0}$ with $\ell=4$, the curve $(C_2,h_2,\kappa_2)$ alone and polynomials of degree at most six, which gives $S[V_1]=-\frac{27\,253\,496\,737}{81}\,S[V_0]+\frac{70\,382\,104\,831\,787\sqrt6}{46\,656\,\pi}$. The conic $C_1$ is needed for the value of $S[V_0]$ itself.

\section{The series (VII7) and its companion}\label{s:VII7}
The point of (VII7) is $(b,r,m)=(73,24,434^2)$, with $\alpha=25$, $\beta=121$ and $e=217^2$. For this point the series with the linear weight is evaluated in a second chart, which exists for all parameters with $m=4\,(b+6r)^2$, and the companion is then obtained in the first chart.

\subsection{A symmetric chart}\label{ss:chart2}
In this subsection $b$ and $r\ne0$ are integers with $|b|+2|r|<|b+6r|$, and
\begin{equation}\label{eq:sigma}
m=4\,(b+6r)^2,\qquad\sigma=b+6r=2\beta-\alpha,\qquad e=\sigma^2 ,
\end{equation}
so that \eqref{eq:hyp} holds. For $(b,r)=(73,24)$ these are the parameters of (VII7), and for $(b,r)=(4,-3)$ those of (VII2), with the roles of $\alpha$ and $\beta$ exchanged. Let $\xi=x(t)$ and $\eta=x(s)$, so that $x=\xi$ and $y=\xi\eta$, and
\begin{equation}\label{eq:uv}
u=\frac{\xi-\alpha}{\sigma-\xi},\qquad v=\frac{\eta-\alpha}{\sigma-\eta},\qquad q=u+v,\qquad p=uv .
\end{equation}
Further let
\begin{equation}\label{eq:PiTh}
\varPi(X)=X\,(1-X^2),\qquad\Th=\sigma\,q+\sigma+\alpha,\qquad P_{\mathrm{II}}=\Th\;\varPi(u)\,\varPi(v),
\end{equation}
a polynomial in $u$ and $v$ of degree seven, and let $\zeta$ be a square root of $-2^{13}r^5$.

\begin{lemma}[The second chart]\label{l:chart2}
After replacing $R_*$ by a smaller number greater than $1$, the following holds. The functions $\sigma-\xi$ and $\sigma-\eta$ have no zeros near $\Gamma$, so that $u$ and $v$ are holomorphic near $\Gamma$. The function
\begin{equation}\label{eq:Z}
Z=\frac{W\,(1+u)^2(1+v)^2}{\zeta\,x}
\end{equation}
is holomorphic without zeros near $\Gamma$ and $Z^2=P_{\mathrm{II}}(u,v)$. The functions $u,v$ with $P_{\mathrm{II}}$ and $Z$ form a chart near $\Gamma$, called the \emph{second chart}, and
\begin{equation}\label{eq:Om2}
\Om=\frac{64\,r^2}{\zeta}\;\frac{\dd u\wedge\dd v}{Z},\qquad g=-\frac{8r\,\Th}{(1+u)(1+v)} .
\end{equation}
For a linear weight $V(n)=v_0+v_1n$,
\begin{equation}\label{eq:RV2}
R_V=\frac{(v_0-\tfrac12v_1)\,\Th+\dfrac{v_1\sigma^2}{16\,r}\,(1+q+p)}{\Th} .
\end{equation}
\end{lemma}
\begin{proof}
On the unit torus $\xi$ and $\eta$ are real and lie between $\alpha$ and $\beta$, while $\sigma-\beta=\beta-\alpha$ and $\sigma-\alpha=2(\beta-\alpha)$ have the same sign; hence $\sigma-\xi$ and $\sigma-\eta$ have no zeros on the unit torus, and none on $\Gamma_R$ for $R$ close to $1$. From \eqref{eq:uv}, $\xi=(\alpha+\sigma u)/(1+u)$ and $1+u=(\sigma-\alpha)/(\sigma-\xi)\ne0$. Since $\alpha=b-2r$, $\beta=b+2r$ and $\sigma=b+6r$, one has $\sigma-\alpha=8r$ and $\sigma-\beta=\beta-\alpha=4r$. Hence
\[
\xi-\alpha=\frac{(\sigma-\alpha)\,u}{1+u}=\frac{8r\,u}{1+u},\qquad\xi-\beta=\frac{(\alpha-\beta)+(\sigma-\beta)\,u}{1+u}=\frac{4r\,(u-1)}{1+u},
\]
and, with $e=\sigma^2$,
\[
e-\xi\eta=\frac{\sigma^2(1+q+p)-(\alpha^2+\alpha\sigma q+\sigma^2p)}{(1+u)(1+v)}=\frac{(\sigma-\alpha)\bigl(\sigma+\alpha+\sigma q\bigr)}{(1+u)(1+v)}=\frac{8r\,\Th}{(1+u)(1+v)} .
\]
The same formulas hold for $\eta$ and $v$. This is the formula for $g=\xi\eta-e$. Further $(\xi-\alpha)(\xi-\beta)=32r^2u(u-1)/(1+u)^2$ and $u(u-1)=-\varPi(u)/(1+u)$, so that $(\xi-\alpha)(\xi-\beta)(\eta-\alpha)(\eta-\beta)=2^{10}r^4\,\varPi(u)\varPi(v)/\bigl((1+u)^3(1+v)^3\bigr)$, and
\begin{align*}
\frac{P(x,y)}{x^2}&=(\xi-\alpha)(\xi-\beta)(\eta-\alpha)(\eta-\beta)(\xi\eta-e)\\
&=-\frac{2^{13}r^5\;\Th\,\varPi(u)\,\varPi(v)}{(1+u)^4(1+v)^4},
\end{align*}
which gives $Z^2=P_{\mathrm{II}}$; the function $Z$ has no zeros because $W$ has none. Since $\dd\xi=8r\,\dd u/(1+u)^2$, one has $\dd x\wedge\dd y=\xi\,\dd\xi\wedge\dd\eta=64r^2\,x\,\dd u\wedge\dd v/((1+u)(1+v))^2$; in particular $\dd u\wedge\dd v$ has no zeros near $\Gamma$, and division by $W$ gives \eqref{eq:Om2}. Finally $R_V=v_0-v_1y/(2g)=v_0-\frac12v_1-v_1e/(2g)$ and $(1+u)(1+v)=1+q+p$ give \eqref{eq:RV2}.
\end{proof}

In the second chart the forms of Lemma~\ref{l:exact} are written as follows. For a rational function $f$ of $u,v$ let $f^{*}(u,v)=f(v,u)$ and
\begin{equation}\label{eq:theta}
\begin{aligned}
\theta_f&=\frac{\varPi(u)\,f\;\dd v-\varPi(v)\,f^{*}\,\dd u}{Z},\\
\fD f&=\Th\,\bigl(\varPi'(u)\,f+2\,\varPi(u)\,f_u\bigr)-\sigma\,\varPi(u)\,f+\Th\,\bigl(\varPi'(v)\,f^{*}+2\,\varPi(v)\,f^{*}_v\bigr)-\sigma\,\varPi(v)\,f^{*} .
\end{aligned}
\end{equation}
Then $E(-\varPi(v)f^{*},\varPi(u)f)=\varPi(u)\varPi(v)\,\fD f$ for the expression \eqref{eq:E} of the second chart. Indeed, with $A=-\varPi(v)f^{*}$, $B=\varPi(u)f$ and $P=P_{\mathrm{II}}$, and since $\partial_u\Th=\partial_v\Th=\sigma$,
\begin{align*}
B_u-A_v&=\varPi'(u)f+\varPi(u)f_u+\varPi'(v)f^{*}+\varPi(v)f^{*}_v,\\
P_u&=\bigl(\sigma\varPi(u)+\Th\varPi'(u)\bigr)\varPi(v),\qquad P_v=\bigl(\sigma\varPi(v)+\Th\varPi'(v)\bigr)\varPi(u),
\end{align*}
so that
\begin{align*}
E(A,B)&=2\Th\varPi(u)\varPi(v)\,(B_u-A_v)-\varPi(u)\varPi(v)\,f^{*}\bigl(\sigma\varPi(v)+\Th\varPi'(v)\bigr)\\
&\qquad-\varPi(u)\varPi(v)\,f\bigl(\sigma\varPi(u)+\Th\varPi'(u)\bigr)\\
&=\varPi(u)\varPi(v)\Bigl(\Th\bigl(\varPi'(u)f+2\varPi(u)f_u\bigr)-\sigma\varPi(u)f\\
&\qquad\qquad\qquad+\Th\bigl(\varPi'(v)f^{*}+2\varPi(v)f^{*}_v\bigr)-\sigma\varPi(v)f^{*}\Bigr).
\end{align*}
By \eqref{eq:exact} and \eqref{eq:Om2}, $2\Th\varPi(u)\varPi(v)\,\dd\theta_f=\varPi(u)\varPi(v)\,\fD f\,\dd u\wedge\dd v/Z$. Hence
\begin{equation}\label{eq:dtheta}
2\,\Th\,Z\;\dd\theta_f=\fD f\;\dd u\wedge\dd v
\end{equation}
at all points near $\Gamma$ where $f$ and $f^{*}$ are regular, and $\int_\Gamma\dd\theta_f=0$ if $f$ and $f^{*}$ are regular near $\Gamma$.

\subsection{Two certificates}\label{ss:cert7}
The first of the following identities holds for all parameters \eqref{eq:sigma}; the second one is special to the point of (VII7). Its polynomials $G_0$ and $N_0$ are those of the note \texttt{sun\_vii7\_square\_zh.md} of \cite{Atlas}.

\begin{lemma}[Certificates]\label{l:cert7}
\begin{enumerate}
\item[(a)] For all parameters \eqref{eq:sigma}, the number $\sigma+\alpha=2\beta$ is not zero, the triple $(q,\varPi(u),-(\sigma+\alpha))$ is a splitting curve of the second chart, and with its form $\omega_q=(\varPi(u)/Z)\,\dd q/q$ one has, where $q\ne0$,
\begin{equation}\label{eq:corner}
\theta_{1/q}=\omega_q-\frac{(1-q^2+3p)\,\dd u}{Z},\qquad\fD\Bigl(\frac1q\Bigr)=-\bigl((\sigma+\alpha)\,q+\sigma\,(1+3p)\bigr).
\end{equation}
\item[(b)] Let $(b,r)=(73,24)$, so that $\Th=217q+242$, and
\begin{align*}
D_0&=13q+14,\qquad B_0=27D_0^2-16\,(q-1)(q+2)=4547q^2+9812q+5324,\\
G_0&=\bigl(B_0^2+3456\,q\,(q+2)\,D_0^2\bigr)\,p+(q+1)\,B_0^2,\\
N_0&=(453q^2+932q+484)\,B_0\\
&\quad+v\,(u+3v)\,(339\,605\,q^3+1\,016\,466\,q^2+1\,008\,828\,q+331\,672).
\end{align*}
Then
\begin{equation}\label{eq:NG}
\fD\Bigl(\frac{N_0}{G_0}\Bigr)=44-61\,q .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\beta=0$, then $|b|+2|r|=|b+6r|$, which is excluded. Since $\varPi(u)+\varPi(v)=q\,(1-q^2+3p)$, one has
\begin{align*}
P_{\mathrm{II}}+(\sigma+\alpha)\,\varPi(u)^2&=\varPi(u)\,\bigl(\sigma q\,\varPi(v)+(\sigma+\alpha)(\varPi(u)+\varPi(v))\bigr)\\
&=q\;\varPi(u)\,\bigl(\sigma\varPi(v)+(\sigma+\alpha)(1-q^2+3p)\bigr),
\end{align*}
which is the divisibility of Definition~\ref{d:split}. Further $\theta_{1/q}-\omega_q=-(\varPi(u)+\varPi(v))\,\dd u/(qZ)$, which is the first formula of \eqref{eq:corner}. With $\varPi'(u)+\varPi'(v)=2-3q^2+6p$,
\[
\fD\Bigl(\frac1q\Bigr)=\frac{\Th\,(2-3q^2+6p)}{q}-\frac{2\,\Th\,(1-q^2+3p)}{q}-\sigma\,(1-q^2+3p)=-\Th\,q-\sigma\,(1-q^2+3p),
\]
which is the second formula.

(b) is an identity between rational functions of $u$ and $v$ with rational coefficients; it is verified by the program.
\end{proof}

\subsection{Proof of (VII7)}\label{ss:proof7}
Let $V_7(n)=2\,800\,512\,n+435\,257$ and let $S[V]$ be the sum \eqref{eq:S} for $(b,r,m)=(73,24,434^2)$.

\begin{proof}[Proof of \eqref{eq:VII7}]
On the unit torus $u$ and $v$ are real and lie in $[0,1]$, because $u=(\xi-25)/(217-\xi)$ with $25\le\xi\le121$. There $q\ge0$ and $p\ge0$, and since $B_0$ and $D_0$ have positive coefficients, $G_0\ge B_0(0)^2>0$. After decreasing $R_*$ once more, $G_0$ has no zeros on $\Gamma$, and $N_0/G_0$ is regular near $\Gamma$. By \eqref{eq:RV2} with $v_0-\frac12v_1=-964\,999$ and $v_1\sigma^2/(16r)=343\,420\,077$, and by Lemma~\ref{l:cert7},
\begin{align*}
\Th\,R_{V_7}&=-964\,999\,(217q+242)+343\,420\,077\,(1+q+p)\\
&=217\,\bigl(2431\,(242q+217\,(1+3p))+480\,(61q-44)\bigr)\\
&=-217\,\Bigl(2431\;\fD\Bigl(\frac1q\Bigr)+480\;\fD\Bigl(\frac{N_0}{G_0}\Bigr)\Bigr).
\end{align*}
By \eqref{eq:Om2} and \eqref{eq:dtheta} this means
\[
R_{V_7}\,\Om=-\frac{2\cdot217\cdot64\cdot24^2}{\zeta}\,\bigl(2431\;\dd\theta_{1/q}+480\;\dd\theta_{N_0/G_0}\bigr)
\]
as smooth $2$-forms on $\Gamma$, where $\dd\theta_{1/q}$ denotes the smooth extension given by \eqref{eq:dtheta}. The integral of $\dd\theta_{N_0/G_0}$ vanishes by \eqref{eq:dtheta}. By \eqref{eq:corner}, on the dense subset of $\Gamma$ where $q\ne0$ the form $\dd\theta_{1/q}$ differs from $\dd\omega_q$ by the differential of a $1$-form that is holomorphic near $\Gamma$; the same then holds for the smooth extensions, so that $\int_\Gamma\dd\theta_{1/q}=-4\pi\ii\,\rho\,k$ by Lemma~\ref{l:quant}, with an integer $k$ and a square root $\rho$ of $-1/242$. With \eqref{eq:integral} and $\sqrt e=217$,
\[
\pi\,S[V_7]=\frac{217}{4\pi\ii}\cdot\frac{2\cdot217\cdot64\cdot24^2\cdot2431}{\zeta}\cdot4\pi\ii\,\rho\,k=\frac{2\cdot217^2\cdot64\cdot24^2\cdot2431\;\rho}{\zeta}\;k .
\]
Now $(\rho/\zeta)^2=\bigl(242\cdot2^{13}\cdot24^5\bigr)^{-1}=\bigl(1\,622\,016\sqrt6\bigr)^{-2}$, and $2\cdot64\cdot24^2/1\,622\,016=1/22$. Hence
\[
\pi\,S[V_7]=\pm\frac{217^2\cdot2431}{22\sqrt6}\;k=\pm\frac{10\,406\,669}{2\sqrt6}\;k .
\]
The terms of $S[V_7]$ are positive, and the program encloses $2\sqrt6\,\pi\,S[V_7]/10\,406\,669$ between two rational numbers in the interval $(0.99,1.01)$, by the method of the proof of Lemma~\ref{l:integers}. Therefore $\pm k=1$.
\end{proof}

\subsection{The companion}\label{ss:comp7}
We return to the first chart for $(b,r,m)=(73,24,434^2)$, where
\[
P=(x-25)(x-121)(y-25x)(y-121x)(y-47\,089),\qquad g=y-47\,089 ,
\]
and write $V_{7S}(n)=n^3\,(a_5n^2+a_4n+a_3)$ with the numbers \eqref{eq:V7S}. A parabola relates the two weights.

\begin{lemma}[A splitting parabola and an identity]\label{l:par7}
Let
\[
C_7=121x^2-50\,114x-96y+5\,697\,769,\qquad h_7=(x-25)(x-121)(11x-2387)(121x-47\,089).
\]
Then $(C_7,h_7,96^{-3})$ is a splitting curve of the first chart, and the polynomials $A$, $B$, of total degree at most seven, that are listed in Appendix~\ref{s:appendix} satisfy
\[
2P\,g^4\bigl(R_{V_{7S}}-\lambda_7R_{V_7}\bigr)+E_4(A,B)+g^4\,c_7\,Q(C_7,h_7)=0
\]
with
\begin{align*}
\lambda_7&=-\frac{956\,271\,297\,240\,856\,069\,119\,239\,499\,803\,331\,634\,525}{3},\\
c_7&=-\frac{27\,117\,192\,755\,862\,316\,809\,352\,835\,064\,536\,653\,518\,978\,409\,021\,069}{10\,871\,635\,968};
\end{align*}
the numbers $\lambda_7$ and $c_7$ are uniquely determined by the existence of such polynomials.
\end{lemma}
\begin{proof}
On the parabola $96y=121x^2-50\,114x+5\,697\,769$ one has $96\,(y-25x)=(11x-2387)^2$, $96\,(y-121x)=(x-121)(121x-47\,089)$ and $96\,(y-47\,089)=(x-25)(121x-47\,089)$; hence $96^3P=h_7^2$ there. Hence $(C_7,h_7,96^{-3})$ is a splitting curve. The displayed identity is an identity between polynomials in $x$ and $y$ in which every term is explicit; it is verified by expansion in exact arithmetic by the program of Section~\ref{s:code}. For the uniqueness, the identity is a system of linear equations for the coefficients of $A$ and $B$ and for $\lambda_7$ and $c_7$; in its reduced row echelon form over $\Q$, with these two unknowns in the last columns, both columns contain pivots, as in the proof of Lemma~\ref{l:ident2}.
\end{proof}

\begin{proposition}[Transfer]\label{p:transfer}
For $(b,r,m)=(73,24,434^2)$,
\begin{multline}\label{eq:transfer}
S[V_{7S}]=-\frac{956\,271\,297\,240\,856\,069\,119\,239\,499\,803\,331\,634\,525}{3}\;S[V_7]\\
+\frac{5\,884\,430\,828\,022\,122\,747\,629\,565\,209\,004\,453\,813\,618\,314\,757\,571\,973\,\sqrt6}{28\,311\,552\;\pi}.
\end{multline}
\end{proposition}
\begin{proof}
By Corollary~\ref{c:sums}, applied to $R_{V_{7S}}-\lambda_7R_{V_7}$, and since $\sqrt e=217$ and $\rho_7=96^{3/2}=384\sqrt6$,
\begin{equation}\label{eq:trans7}
\pi\,S[V_{7S}]-\lambda_7\,\pi\,S[V_7]=217\cdot384\sqrt6\;c_7\,k_7
\end{equation}
with an integer $k_7$. The program encloses the two sums between rational numbers: it adds the terms with $n\le160$ exactly and bounds the rest by a geometric series of ratio less than $(121/217)^2(161/160)^5$, using \eqref{eq:CT}. Together with the enclosures of $\pi$ and $\sqrt6$ this shows that the quotient of the left-hand side of \eqref{eq:trans7} by $217\cdot384\sqrt6\,c_7$ lies within $10^{-6}$ of $-1$. Hence $k_7=-1$, and \eqref{eq:trans7} is \eqref{eq:transfer}, because $217\cdot384\,c_7=-5\,884\,430\,828\,022\,122\,747\,629\,565\,209\,004\,453\,813\,618\,314\,757\,571\,973/28\,311\,552$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:VII7S}]
By \eqref{eq:transfer} and \eqref{eq:VII7}, $\pi\,S[V_{7S}]$ equals
\begin{multline*}
-\frac{956\,271\,297\,240\,856\,069\,119\,239\,499\,803\,331\,634\,525}{3}\cdot\frac{10\,406\,669\sqrt6}{12}\\
+\frac{5\,884\,430\,828\,022\,122\,747\,629\,565\,209\,004\,453\,813\,618\,314\,757\,571\,973\sqrt6}{28\,311\,552}\\
=-\frac{1\,941\,824\,970\,252\,133\,568\,742\,562\,638\,158\,781\,654\,482\,433\,600\,879\,227\sqrt6}{28\,311\,552},
\end{multline*}
an identity between rational numbers that is checked by the program.
\end{proof}

The relation \eqref{eq:transfer} does not depend on the second chart; it shows that \eqref{eq:VII7} and \eqref{eq:VII7S} are equivalent.

\section{A system of rank four and the five companions}\label{s:system}
The proof of Theorem~\ref{t:C} is algebraic. It takes place in the module generated by the generating function of the squares of Legendre polynomials over the ring of differential operators in two variables, which has rank four \cite[Section~2]{vHvSZ25}.

\subsection{The generating function}\label{ss:H}
For $n\ge0$ let
\begin{equation}\label{eq:pn}
p_n(x)=\sum_{k=0}^{n}\binom nk\binom{n+k}{k}\binom{2k}{k}x^k,\qquad h_{n,k}=\binom{2n}n\binom nk\binom{n+k}{k}\binom{2k}{k},
\end{equation}
with $h_{n,k}=0$ unless $0\le k\le n$, and
\begin{equation}\label{eq:H}
H(x,z)=\sum_{n=0}^{\infty}\binom{2n}{n}p_n(x)\,z^n=\sum_{n,k}h_{n,k}\,x^kz^n,\qquad N=z\frac{\partial}{\partial z},\quad K=x\frac{\partial}{\partial x}.
\end{equation}
In this section $x$ and $z$ are independent complex variables. By Clausen's identity, $P_n(y)^2=p_n\bigl((y^2-1)/4\bigr)$ for the Legendre polynomial $P_n$; see the display before (4) in \cite{Zud14}. The generating functions $\sum_nT_n(b,c)v^n=(1-2bv+\Delta v^2)^{-1/2}$, $\Delta=b^2-4c$, and $\sum_nP_n(y)s^n=(1-2ys+s^2)^{-1/2}$ coincide for $s=\sqrt\Delta\,v$ and $y=b/\sqrt\Delta$; hence $T_n(b,c)=\Delta^{n/2}P_n(b/\sqrt\Delta)$ whenever $\Delta\ne0$. Since $\bigl((b/\sqrt\Delta)^2-1\bigr)/4=(b^2-\Delta)/(4\Delta)=c/\Delta$, this gives $T_n(b,c)^2=\Delta^np_n(c/\Delta)$, and therefore
\begin{equation}\label{eq:SH}
\sum_{n=0}^{\infty}V(n)\binom{2n}{n}\frac{T_n(b,c)^2}{m^n}=\bigl(V(N)H\bigr)(x_0,z_0),\qquad x_0=\frac{c}{\Delta},\quad z_0=\frac{\Delta}{m},
\end{equation}
for every polynomial $V$, as soon as the point $(x_0,z_0)$ lies in the domain of the following lemma.

\begin{lemma}[Domain of convergence]\label{l:domain}
For $x\in\C$ choose complex numbers $a,a'$ with $a^2=1+4x$ and $a'^2=4x$, and put $\tau(x)=\max(|a+a'|,|a-a'|)$. Then $|p_n(x)|\le\tau(x)^{2n}$, the function $\tau$ is continuous, and the series \eqref{eq:H} converges locally uniformly on the connected open set
\[
\cD=\{(x,z)\in\C^2:\ 4\,|z|\,\tau(x)^2<1\},
\]
which contains the origin. On $\cD$ the function $H$ is holomorphic and the functions $N^iK^jH$ are given by termwise differentiation. For real $x$ one has $\tau(x)^2=1+8x+4\sqrt{x+4x^2}$ if $x\ge0$ and $\tau(x)=1$ if $-\frac14\le x\le0$.
\end{lemma}
\begin{proof}
By Laplace's integral, $P_n(y)=\frac1\pi\int_0^\pi(y+\sqrt{y^2-1}\,\cos\vartheta)^n\,\dd\vartheta$ for either value of the square root. For $y=a$ and $\sqrt{y^2-1}=a'$ the number $a+a'\cos\vartheta$ lies on the segment between $a-a'$ and $a+a'$, so its absolute value is at most $\tau(x)$; hence $|p_n(x)|=|P_n(a)|^2\le\tau(x)^{2n}$. Since $\tau(x)^2=|1+4x|+4|x|+2\,|\operatorname{Re}(a\bar a')|$ does not depend on the choice of the square roots and is continuous, and $\binom{2n}n\le4^n$, the terms of \eqref{eq:H} are bounded by $(4|z|\tau(x)^2)^n$, locally uniformly on $\cD$. The set $\cD$ is open; it is connected because it contains $\C\times\{0\}$ and its intersection with every line $x=\mathrm{const}$ is a disc around~$0$. By Weierstrass' theorem on locally uniformly convergent series of holomorphic functions, $H$ is holomorphic on $\cD$ and its partial derivatives of all orders are obtained by termwise differentiation; this gives the statement about $N^iK^jH$. The statement about real $x$ follows from the formulas $(a+a')^2=1+8x+4\sqrt{x+4x^2}$ for $x\ge0$ and $|a\pm a'|^2=(1+4x)-4x=1$ for $-\frac14\le x\le0$, where $a$ is real and $a'$ is purely imaginary.
\end{proof}

For fixed $x$ the lemma gives the radius of convergence stated in \cite[Remark~1]{vHvSZ25}.

\subsection{Two relations and a connection}\label{ss:conn}
With the convention that $h_{n,k}=0$ unless $0\le k\le n$, the coefficients satisfy two recurrences for all integers $n,k\ge0$:
\begin{align}
n\,(n-k)\,h_{n,k}&=2\,(2n-1)(n+k)\,h_{n-1,k},\label{eq:R1}\\
k^3\,h_{n,k}&=2\,(2k-1)(n-k+1)(n+k)\,h_{n,k-1}.\label{eq:R2}
\end{align}
For $0\le k\le n-1$, respectively $1\le k\le n$, they express the quotients of the binomial coefficients in \eqref{eq:pn}; in the remaining cases both sides vanish.

\begin{lemma}[Two relations]\label{l:rel}
On $\cD$,
\begin{align}
N(N-K)H&=2z\,(2N+1)(N+K+1)H,\label{eq:E1}\\
2\,(1+4x)\,K^2H&=4x\,NH-2\,(2x+z)\,KH+(1+8x-4z)\,NKH.\label{eq:E2}
\end{align}
\end{lemma}
\begin{proof}
Both sides are holomorphic on the connected set $\cD$, so it suffices to compare the coefficients of $x^kz^n$ in the double series, which converges absolutely near the origin. For \eqref{eq:E1} the coefficient on the left is $n(n-k)h_{n,k}$ and the one on the right is $2(2n-1)(n+k)h_{n-1,k}$; they agree by \eqref{eq:R1}. For \eqref{eq:E2} the difference of the coefficients of the two sides is
\begin{multline*}
2k^2h_{n,k}+8(k-1)^2h_{n,k-1}-4n\,h_{n,k-1}+4(k-1)h_{n,k-1}+2k\,h_{n-1,k}\\
-nk\,h_{n,k}-8n(k-1)h_{n,k-1}+4(n-1)k\,h_{n-1,k}\\
=k\,(2k-n)\,h_{n,k}-4\,(2k-1)(n-k+1)\,h_{n,k-1}+2k\,(2n-1)\,h_{n-1,k}.
\end{multline*}
Multiplied by $n+k$, this is $k\,h_{n,k}\bigl((n+k)(2k-n)-2k^2+n(n-k)\bigr)=0$ by \eqref{eq:R2} and \eqref{eq:R1}. Hence the difference vanishes for $n+k>0$, and for $n=k=0$ it is $4\,h_{0,-1}=0$.
\end{proof}

A system of two partial differential equations of rank four for the function $\sum_n\binom{2n}nP_n(y)^2z^n$, in the variables $y$ and $z$, is given in \cite[Section~2]{vHvSZ25}, where it was obtained by creative telescoping. With $x=(y^2-1)/4$ one has $y\,\partial/\partial y=\frac{1+4x}{2x}\,K$, and solving the two equations of \cite{vHvSZ25} for $N^2H$ and $K^2H$ gives exactly \eqref{eq:E1} and \eqref{eq:E2}. This equivalence is verified by the program; it is not used below, since the lemma has been proved directly.

\begin{lemma}[The connection]\label{l:conn}
Let $G=(H,\,NH,\,KH,\,NKH)^{\mathsf t}$ and $D=(1-4z)^2-64xz$. There are $4\times4$ matrices $\OmN$, $\OmK$ with entries in $\Q(x,z)$, whose denominators divide $2\,(1-4z)(1+4x)\,D$, such that
\begin{equation}\label{eq:conn}
N\,G=\OmN\,G,\qquad K\,G=\OmK\,G
\end{equation}
at all points of $\cD$ where $(1-4z)(1+4x)D\ne0$. Consequently, for every row vector $\nu$ of rational functions, $N(\nu\,G)=(N\nu+\nu\,\OmN)\,G$ and $K(\nu\,G)=(K\nu+\nu\,\OmK)\,G$.
\end{lemma}
\begin{proof}
The relation \eqref{eq:E1} reads $(1-4z)\,N^2H=(1+4z)\,NKH+2z\,(3NH+KH+H)$, and \eqref{eq:E2} expresses $K^2H$ as $\gamma_1NH+\gamma_2KH+\gamma_3NKH$ with $\gamma_3=(1+8x-4z)/(2(1+4x))$. This gives the first three rows of $\OmN$ and of $\OmK$. Applying $K$ to the first relation and $N$ to the second one gives two linear equations for the two functions $N^2KH$ and $NK^2H$ with coefficients in $\Q(x,z)$ and with right-hand sides that are combinations of the entries of $G$; the determinant of this system is $(1-4z)-(1+4z)\gamma_3=D/(2(1+4x))$. Solving it gives the fourth rows. The program carries out this computation, determines the least common denominator of the entries, and verifies in addition that the two matrices satisfy the integrability condition $N\OmK-K\OmN+\OmK\OmN-\OmN\OmK=0$.
\end{proof}

\subsection{The satellite identity}\label{ss:sat}
On the curve $z=x/(1+x)^2$ the four entries of $G$ satisfy a linear relation, which was discovered by Zudilin \cite[Theorem~2]{Zud14}; the proof is described there as a routine verification with differential operators. With the connection it becomes the statement that a row vector is an eigenvector.

\begin{proposition}[Satellite identity]\label{p:sat}
For $-\frac17\le x\le\frac1{14}$ and $z=x/(1+x)^2$ the point $(x,z)$ lies in $\cD$, and
\begin{equation}\label{eq:sat}
2x\,(3+4x)\,H-(1-x)(3+5x)\,NH+4\,(1+x)(1+4x)\,KH=0
\end{equation}
at this point.
\end{proposition}
\begin{proof}
For $-\frac17\le x\le0$ one has $4|z|\tau(x)^2=4|x|/(1+x)^2\le\frac79$, and for $0\le x\le\frac1{14}$ the increasing function $4x\,(1+8x+4\sqrt{x+4x^2})/(1+x)^2$ is at most its value $(88+48\sqrt2)/225<1$ at $x=\frac1{14}$; so the arc lies in $\cD$ by Lemma~\ref{l:domain}. On the curve,
\[
(1-4z)(1+4x)\,D=\frac{(1-x)^2(1+4x)(1+3x)^2(1-10x-7x^2)}{(1+x)^6},
\]
which has no zero in $[-\frac17,\frac1{14}]$.

Let $\psi(x)=\bigl(2x(3+4x),\,-(1-x)(3+5x),\,4(1+x)(1+4x),\,0\bigr)$ and $\Psi(x)=\psi(x)\,G\bigl(x,x/(1+x)^2\bigr)$, a real-analytic function on a neighbourhood of the interval. By the chain rule and Lemma~\ref{l:conn}, for $x\ne0$,
\[
\Psi'=(\psi'+\psi\,\Omega_{\mathrm c})\,G,\qquad\Omega_{\mathrm c}=\frac1x\,\OmK+\frac{1-x}{x\,(1+x)}\,\OmN ,
\]
with the matrices evaluated on the curve; here $(1-x)/(x(1+x))$ is the logarithmic derivative of $x/(1+x)^2$. The program verifies the identity of rational functions
\[
\psi'+\psi\,\Omega_{\mathrm c}=\frac{2}{1+x}\;\psi .
\]
Hence $\Psi'=2\Psi/(1+x)$ for $x\ne0$, and by continuity on the whole interval; that is, $\Psi(x)=\Psi(0)\,(1+x)^2$. Since $G(0,0)=(1,0,0,0)^{\mathsf t}$ and $\psi(0)=(0,-3,4,0)$, one has $\Psi(0)=0$.
\end{proof}

\subsection{Proof of Theorem~\ref{t:C}}\label{ss:proofC}
The input is the following theorem.

\begin{theorem}[Zudilin \cite{Zud14}]\label{t:Zud}
For each row of Table~\textup{\ref{tab:Z}},
\[
\sum_{n=0}^{\infty}(d_0n+e_0)\binom{2n}{n}\frac{T_n(b,c)^2}{m^n}=\frac{C_0}{\pi}.
\]
\end{theorem}

\begin{table}[ht]
\centering
\caption{The series (VII1) and (VII3)--(VII6) of \cite{Sun14}, proved in \cite{Zud14}, and their points $(x_0,z_0)=(c/\Delta,\Delta/m)$, $\Delta=b^2-4c$.}\label{tab:Z}
\smallskip
\footnotesize\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{2.0}
\begin{tabular}{@{}lcccccc@{}}
\toprule
label&$d_0n+e_0$&$(b,c)$&$m$&$C_0$&$x_0$&$z_0$\\
\midrule
(VII1)&$221n+28$&$(6,2)$&$450$&$\dfrac{2\,700}{7}$&$\dfrac{1}{14}$&$\dfrac{14}{225}$\\
(VII3)&$560n+71$&$(5,1)$&$22^2$&$\dfrac{605\sqrt{7}}{3}$&$\dfrac{1}{21}$&$\dfrac{21}{484}$\\
(VII4)&$3696n+445$&$(7,1)$&$46^2$&$\dfrac{1\,587\sqrt{7}}{2}$&$\dfrac{1}{45}$&$\dfrac{45}{2116}$\\
(VII5)&$56n+19$&$(3,-3)$&$-108$&$9\sqrt{7}$&$-\dfrac{1}{7}$&$-\dfrac{7}{36}$\\
(VII6)&$450296n+53323$&$(171,-171)$&$-5177196$&$\dfrac{113\,535\sqrt{7}}{2}$&$-\dfrac{1}{175}$&$-\dfrac{175}{30276}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\textup{\ref{t:C}}]
Fix a row of Table~\ref{tab:C} and the row of Table~\ref{tab:Z} with the same $(b,c,m)$. The point $(x_0,z_0)$ is rational, satisfies $z_0=x_0/(1+x_0)^2$ and $-\frac17\le x_0\le\frac1{14}$, and $(1-4z_0)(1+4x_0)D(x_0,z_0)\ne0$. By Proposition~\ref{p:sat} it lies in $\cD$, and by \eqref{eq:SH} the two series are the values at $(x_0,z_0)$ of $V(N)H$ for the two weights.

Define row vectors $\nu_j$ of rational functions by $\nu_0=(1,0,0,0)$ and $\nu_{j+1}=N\nu_j+\nu_j\,\OmN$, so that $N^jH=\nu_j\,G$ by Lemma~\ref{l:conn}. Then the series of Table~\ref{tab:C} is $\varsigma\,G(x_0,z_0)$ with $\varsigma=(a_5\nu_5+a_4\nu_4+a_3\nu_3)(x_0,z_0)\in\Q^4$, and the series of Table~\ref{tab:Z} is $\varsigma_0\,G(x_0,z_0)$ with $\varsigma_0=(e_0,d_0,0,0)$. The program computes $\varsigma$ and verifies that
\[
\varsigma=\lambda\,\varsigma_0+\mu\,\psi(x_0)
\]
with rational numbers $\lambda$ and $\mu$, where $\lambda$ is given in Table~\ref{tab:lam}, and that $\lambda\,C_0=C$. Since $\psi(x_0)\,G(x_0,z_0)=0$ by Proposition~\ref{p:sat}, the series of Table~\ref{tab:C} is $\lambda$ times the series of Table~\ref{tab:Z}, and Theorem~\ref{t:Zud} gives the claim.
\end{proof}

\begin{table}[ht]
\centering
\caption{The factors $\lambda$ in the proof of Theorem~\ref{t:C}: the series of Table~\ref{tab:C} is $\lambda$ times the series of Table~\ref{tab:Z}.}\label{tab:lam}
\smallskip
\footnotesize\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{2.0}
\begin{tabular}{@{}lc@{}}
\toprule
series&$\lambda$\\
\midrule
(VII1S)&$-565\,006\,266\,222\,074\,352$\\
(VII3S)&$-\dfrac{1\,423\,377\,717\,596\,591\,071}{512}$\\
(VII4S)&$-\dfrac{425\,853\,605\,470\,036\,064\,115\,939}{1\,229\,312}$\\
(VII5S)&$\dfrac{9\,297\,053\,829}{512}$\\
(VII6S)&$\dfrac{30\,888\,179\,748\,355\,444\,300\,584\,127\,347\,806\,025}{512}$\\
\bottomrule
\end{tabular}
\end{table}

\section{Remarks}\label{s:remarks}
This section collects observations on the points of (VII2) and (VII7): they lie on a curve along which the generating function satisfies an equation of order three without logarithmic singularities, and the curves used in Sections~\ref{s:VII2} and~\ref{s:VII7} are compared with the other curves of low degree.

\begin{remark}[A curve through the two points]\label{r:curve}
The points of (VII2) and (VII7) satisfy $m=4\,(b+6r)^2$ and $c=r^2$, with $(b,r)=(4,-3)$ and $(73,24)$. For all parameters on this curve the second chart of Lemma~\ref{l:chart2} exists, and the line $q=0$ is a splitting curve (Lemma~\ref{l:cert7}\,(a)); in the first chart this line is the conic $\beta x^2-\alpha\sigma\,x-xy+\beta y=0$, which is $121x^2-5425x-xy+121y=0$ for (VII7). In the first chart there is also a splitting parabola for all parameters on the curve,
\[
y=\beta x+\frac{\beta\,(x-\beta)(x-e/\beta)}{\beta-\alpha},\qquad
\beta\,(\beta-\alpha)^3\,P=\bigl((x-\alpha)(x-\beta)(\beta x-\beta\sigma)(\beta x-e)\bigr)^2\ \text{on it};
\]
it passes through the points $(\alpha,e)$, $(\beta,\beta^2)$ and $(e/\beta,e)$ and is tangent to the line $y=\alpha x$. For $(b,r)=(4,-3)$ and $(73,24)$ these are the parabolas $C_2$ and $C_7$ of Lemmas~\ref{l:conics} and~\ref{l:par7}. Thus the curve plays for (VII2) and (VII7) the role that the curve $z=x/(1+x)^2$ plays for the other five series; in the coordinates of Section~\ref{s:system} it is $x=1/(w^2-4)$, $z=(w^2-4)/(4(w+6)^2)$ with $w=b/r$.
\end{remark}

\begin{proposition}[An equation of order three]\label{p:ode}
For real $w>-2$ let
\[
F(w)=\sum_{n=0}^{\infty}\binom{2n}n\frac{T_n(w,1)^2}{(2w+12)^{2n}} .
\]
Then
\begin{multline}\label{eq:ode}
4\,(w-2)(w+2)(w+4)(w+6)^3(3w+10)\,F'''
+12\,(w+6)^2(3w^4+47w^3+198w^2+212w-104)\,F''\\
+3\,(w+6)(3w^4+48w^3+632w^2+2432w+2416)\,F'
+12\,(3w+10)(w^2-20w-28)\,F=0 .
\end{multline}
The local exponents of this equation are $(0,\frac12,1)$ at $w=-2,\,2,\,-4,\,-\frac{10}3$, $(1,2,3)$ at $w=-6$ and $(-\frac12,0,\frac12)$ at $w=\infty$.
\end{proposition}
\begin{proof}
For complex $w$ one has $|T_n(w,1)|\le(|w|+2)^n$ as in \eqref{eq:CT}, and $|w|+2<|w+6|$ on a complex neighbourhood of the half-line $w>-2$; so the series converges locally uniformly there and $F$ is analytic. For real $w>-2$, $w\ne2$, the point $(x,z)$ of Remark~\ref{r:curve} lies in $\cD$: from the definition of $\tau$ one finds $\tau(x)^2=(|w|+2)^2/|w^2-4|$, so that $4|z|\tau(x)^2=\bigl((|w|+2)/(w+6)\bigr)^2<1$. Moreover $F(w)=H(x,z)$, because $T_n(w,1)^2=(w^2-4)^n\,p_n\bigl(1/(w^2-4)\bigr)$ as in \eqref{eq:SH}. By Lemma~\ref{l:conn} the derivatives of $F$ are $\nu^{(j)}G$ with $\nu^{(0)}=(1,0,0,0)$ and $\nu^{(j+1)}=\frac{\dd}{\dd w}\nu^{(j)}+\nu^{(j)}\bigl(\frac{x'}{x}\OmK+\frac{z'}{z}\OmN\bigr)$. The program verifies that the combination of $\nu^{(0)},\dots,\nu^{(3)}$ with the coefficients of \eqref{eq:ode} vanishes identically, that $\nu^{(0)},\nu^{(1)},\nu^{(2)}$ are linearly independent over $\Q(w)$, and computes the indicial polynomials. The equation then holds for all $w>-2$ by analytic continuation.
\end{proof}

At no point do the three exponents of \eqref{eq:ode} coincide. On Zudilin's curve, by contrast, the corresponding equation of order three, which is written in \cite{Zud14} in a parameter $v$ with $x=v/(1+5v+8v^2)$, has the exponents $(0,0,0)$ at $v=0$; this is the cusp at which the modular parametrisation is expanded. The absence of such a point on the curve of Remark~\ref{r:curve} indicates that no expansion in powers of a modular parameter is available there, in agreement with the description of the generating function in \cite{vHvSZ25}; we do not pursue this.

\begin{remark}[The choice of curves]\label{r:conics}
The conics over which the double plane $w^2=P(x,y)$ splits can be enumerated: such a conic meets the six lines of the branch locus, the line at infinity included, with even total multiplicity at each point, which leaves $98$ combinatorial types. For the plane of (VII2) there are thirteen smooth splitting conics, eleven with rational coefficients, among them $C_1$ and $C_2$, and two conjugate ones over $\Q(\sqrt5)$. For the plane of (VII7) there are twelve, ten with rational coefficients, among them $C_7$ and the conic of Remark~\ref{r:curve}, and two conjugate ones over $\Q(\sqrt{-51})$; none of them is of the type of $C_1$, that is, tangent to the lines $x=\alpha$ and $y=\alpha x$ and to the line at infinity and passing through the vertices of the triangle formed by the other three lines (with $\alpha$ as in Section~\ref{ss:chart2}). With these twelve conics and polynomials $A$, $B$ of degree at most five, the identity \eqref{eq:identl} for the weight $V_7$ with $\ell=0$ has no solution. These statements are the result of a computation that is not used in the proofs (program \texttt{conics.py}). They are the reason why the exact form with poles along the sextic $G_0=0$ of \cite{Atlas} is used in Section~\ref{s:VII7}.
\end{remark}

\begin{remark}[The field $\Q(\sqrt2)$]\label{r:rm}
The two algebraic numbers on the right-hand side of \eqref{eq:VII2} differ by the factor $\sqrt2$, and the ring $\Z[\sqrt2]$ enters the proof of Lemma~\ref{l:integers}. By \cite[Theorem~3]{vHvSZ25} the curves of genus two whose periods represent the generating function have real multiplication by $\Z[\sqrt2]$. We do not know whether there is a direct link between the two facts.
\end{remark}

\section{Code and reproducibility}\label{s:code}
The computations referred to in the text are collected in a package archived on Zenodo, \doi{10.5281/zenodo.25640132}, together with the programs of the other papers of this series; the folder of the present paper is \texttt{06\_Type\_VII}. The programs require Python~3 with SymPy and mpmath. The verification program ends with the line \texttt{ALL CHECKS PASSED}, and a failed check stops it with the name of the statement.

\smallskip\noindent
\emph{The program} \texttt{verify\_vii.py} (about fifteen seconds). Block~1 sums the fourteen series of the text numerically and compares them with their constants to forty digits. Block~2 verifies the identities of Lemma~\ref{l:torus}, checks the three splitting curves of Lemmas~\ref{l:conics} and~\ref{l:par7} by polynomial division, solves the linear systems of Lemmas~\ref{l:ident2} and~\ref{l:par7} by exact elimination and verifies the resulting identities \eqref{eq:identl} by substitution; with the option \texttt{--show} it prints the polynomials $A$ and $B$. Block~3 verifies the formulas of Lemma~\ref{l:chart2} for symbolic $b$ and $r$, the two certificates of Lemma~\ref{l:cert7} and the decomposition of $\Th\,R_{V_7}$ in Section~\ref{ss:proof7}. Block~4 contains the exact rational enclosures of Lemma~\ref{l:integers}, of the proof of \eqref{eq:VII7} and of Proposition~\ref{p:transfer}. Block~5 verifies the recurrences \eqref{eq:R1}, \eqref{eq:R2} and the relations of Lemma~\ref{l:rel} once more by computer, compares them with the system of \cite{vHvSZ25}, builds the matrices of Lemma~\ref{l:conn} and checks their integrability, verifies the identity in the proof of Proposition~\ref{p:sat}, and carries out the computation in the proof of Theorem~\ref{t:C}. Block~6 verifies Remark~\ref{r:curve} and Proposition~\ref{p:ode}.

\smallskip\noindent
\emph{The program} \texttt{conics.py} (about twenty seconds) performs the enumeration of Remark~\ref{r:conics}. It is exploratory and is not used in any proof.

\smallskip\noindent
The statements proved by computation are the following: the divisibility in Definition~\ref{d:split} for the three splitting curves of the first chart; the polynomial identities of Lemmas~\ref{l:ident2} and~\ref{l:par7}; the identity \eqref{eq:NG}; the rational enclosures in the proofs of Lemma~\ref{l:integers}, of \eqref{eq:VII7} and of Proposition~\ref{p:transfer}; the matrices of Lemma~\ref{l:conn}; the identity of rational functions in the proof of Proposition~\ref{p:sat}; the vectors $\varsigma$ in the proof of Theorem~\ref{t:C}; and Proposition~\ref{p:ode}. Everything else is proved in the text.

\section{Provenance statement}\label{s:provenance}
The following statement describes the contributions of the two authors, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions.} V.M. found the proof of (VII2) and of its companion with two conics, and the reductions of the five companions to the system of rank four. The audit carried out by S.P.M. added the proof of (VII7) on the torus, which uses the identities of the note \texttt{sun\_vii7\_square\_zh.md} of \cite{Atlas}, the transfer along a parabola that gives the companion of (VII7), and the presentation of the system as an integrable connection.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT and Codex (OpenAI) extensively for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) for the independent audit of the arguments, for working out and writing the detailed proofs of the present version, for the verification programs and for the preparation of the manuscript.

\smallskip\noindent\emph{Verification.} All polynomial identities, the connection and the reductions were verified in exact arithmetic by the program \texttt{verify\_vii.py}, written during the audit, which also determines the integers by rational enclosures of the sums; the program \texttt{conics.py} is used only for the remarks of the last section. Every series was compared numerically with its closed form. The authors are responsible for the content.

\appendix
\section{The polynomials of the exact primitives}\label{s:appendix}
This appendix lists the polynomials $A$ and $B$ of Lemma~\ref{l:ident2}\,(b) and of Lemma~\ref{l:par7}. They are the solutions computed by the program of Section~\ref{s:code}, which prints them with the option \texttt{--show}; the lists below are generated from that output. In both cases the polynomials are not unique, since the pairs $(A,B)$ with $E_4(A,B)=0$ may be added, but the constants of the two lemmas are.

\subsection*{The companion of \textup{(VII2)}}
For $(b,r,m)=(4,-3,14^2)$, $\ell=4$ and the weight $V_1$:
{\small
\begin{align*}
A&=\frac{7}{2916}\bigl(-27253496737\,y^{6}+20959753554559470\,x^{2}y^{3}+4191950710911894\,xy^{4}\\
&\qquad+557832875031276\,y^{5}-4091919445404909720\,x^{2}y^{2}-902222903299219824\,xy^{3}\\
&\qquad+532548891599433324\,y^{4}-35009073979822545120\,x^{2}y\\
&\qquad+9365862985655129856\,xy^{2}-34875545915010993640\,y^{3}\\
&\qquad+6239736974536737141120\,x^{2}+1387983690826637608704\,xy\\
&\qquad-2377270100820661628064\,y^{2}-24958947898146948564480\,x\\
&\qquad+67087535249704603073664\,y-2456874669570851423369728\bigr),\\
B&=\frac{7}{46656}\bigl(218027973896\,y^{6}-503034085309427280\,x^{3}y^{2}-134228604918362388\,x^{2}y^{3}\\
&\qquad+66486308139708\,xy^{4}-242395655953521\,y^{5}-132107264345746851840\,x^{3}y\\
&\qquad-64529780558847765840\,x^{2}y^{2}+1021703573765368032\,xy^{3}\\
&\qquad+111290771095114380\,y^{4}+1732003092683273329920\,x^{3}\\
&\qquad+246684605009664757824\,x^{2}y+573817935717744153408\,xy^{2}\\
&\qquad-24281666818237643920\,y^{3}-7496689636425616709376\,x^{2}\\
&\qquad+7121089162385319830016\,xy+4999970684243605586880\,y^{2}\\
&\qquad+12605023232434759397376\,x-240156984464890667414016\,y\\
&\qquad+7266816466033933516875776\bigr).
\end{align*}}

\subsection*{The transfer at the point of \textup{(VII7)}}
For $(b,r,m)=(73,24,434^2)$, $\ell=4$ and the weights $V_{7S}$, $V_7$:
{\footnotesize
\begin{align*}
A&=\frac{2217373921}{5435817984}\bigl(16277355486248069602532600306025826049101559\,x^{3}y^{4}\\
&\qquad-3065937569967741398054630463241800491304573247004\,x^{3}y^{3}\\
&\qquad-8872503975995796947397005398214325265028870445\,x^{2}y^{4}\\
&\qquad+12914265509750534560687021730400655377799584\,xy^{5}\\
&\qquad+216557901348316462039491740825389715002561574442257034\,x^{3}y^{2}\\
&\qquad+1535004100792757326956766267506149065161612503912820\,x^{2}y^{3}\\
&\qquad+1812565586427157084676573919390118026479229833109\,xy^{4}\\
&\qquad+22806988124890709049795649645238617463468798304\,y^{5}\\
&\qquad-6798330011060582587318417722484517526503747985940960982684\,x^{3}y\\
&\qquad-113268213490557483269596185264840587884675384038928718670\,x^{2}y^{2}\\
&\qquad-114001275551477987839742464162739099218749751352484180\,xy^{3}\\
&\qquad+6134196557255548575913065134169069609936835260452257\,y^{4}\\
&\qquad+80031640472707943363559243033518361451383747227493477928401719\,x^{3}\\
&\qquad+3724314237939538696975310705689578869341324304151346371954420\,x^{2}y\\
&\qquad+6560757638729569561745047481076118772512548678954972709950\,xy^{2}\\
&\qquad-23227679630802294634616466796241571502131083196164434948\,y^{3}\\
&\qquad-40868188483935167738860366174497223269648025599324363113198193645\,x^{2}\\
&\qquad-404727550050206025822277537410362408857789429135792916680041204\,xy\\
&\qquad-817652219458111031207376024024878046088323002121721955448186\,y^{2}\\
&\qquad+4511984738030054176666519299430333821194543751002323852835707197141\,x\\
&\qquad+10598756699539662524423972094498546209020688775114820765751001500\,y\\
&\qquad-89909413414348660598919991267338574274080370718720864584726389759775\bigr),\\
B&=\frac{2217373921}{113246208}\bigl(-134523599059901401673823143025006826852079\,x^{2}y^{4}\\
&\qquad+4255789315934593839598252539997137014317669300800\,x^{3}y^{2}\\
&\qquad-111920119723729526042649953167064861710386195364\,x^{2}y^{3}\\
&\qquad+19640445462745604644378178881650996720403534\,xy^{4}\\
&\qquad+352570292862160514239516635518848420068114200467401600\,x^{3}y\\
&\qquad-21351697808365490177147501148108587769897033229408314\,x^{2}y^{2}\\
&\qquad+16340337479664510802226893162391469809716384523144\,xy^{3}\\
&\qquad-406933887156201740063315007650645651227538975\,y^{4}\\
&\qquad+5875095605317021270330489074504131204788611210891868084800\,x^{3}\\
&\qquad-235231725080956648182119904197978524703302094717014872292\,x^{2}y\\
&\qquad+3039505237643601909943443530414766181276082362312681044\,xy^{2}\\
&\qquad-338558362164281816279016108330371206673918240976100\,y^{3}\\
&\qquad-2043944272738529741073220719697184088550614126918351850445903\,x^{2}\\
&\qquad+27894968635077892668634507232629608155216228987934928689032\,xy\\
&\qquad-62709316518923094416612622738738742441565126872261829850\,y^{2}\\
&\qquad+190954490102971706141075249414033813061601174871656211026025038\,x\\
&\qquad-555863298527320669637030188121985632504406199882542072043300\,y\\
&\qquad-3588195450945790022705032177329232321270717592637620807946936575\bigr).
\end{align*}}


\begin{thebibliography}{99}
\bibitem{Atlas} \emph{Pi Atlas}, an anonymous public collection of series for $1/\pi$ with notes in Chinese, GitHub repository \href{https://github.com/Ceruicis/reciprocal-of-pi-atlas}{\nolinkurl{Ceruicis/reciprocal-of-pi-atlas}}, notes \texttt{sun\_vii7\_square\_zh.md}, \texttt{sun\_vii2\_square\_zh.md}, \texttt{sun\_vii\_ix\_complete\_zh.md} and \texttt{sun\_primed\_S\_zh.md}; version of commit \texttt{0ac57ff} of 23~December 2026 (the notes were added to the repository between 20 and 23~December 2026).
\bibitem{Coo12} S. Cooper, \emph{Sporadic sequences, modular forms and new series for $1/\pi$}, Ramanujan J. \textbf{29} (2012), no.~1--3, 163--183. \doi{10.1007/s11139-011-9357-3}.
\bibitem{Ful89} W. Fulton, \emph{Algebraic Curves. An Introduction to Algebraic Geometry}, Advanced Book Classics, Addison-Wesley, Redwood City, CA, 1989.
\bibitem{vHvSZ25} M. van Hoeij, D. van Straten and W. Zudilin, \emph{A hyperelliptic saga on a generating function of the squares of Legendre polynomials}, J. Exp. Math. \textbf{1} (2025), no.~2, 278--305. \doi{10.56994/JXM.001.002.005}. Numbers of sections and theorems refer to \arxiv{2306.04921v4}.
\bibitem{MP3} V. Men\dj{}u\v{s}i\'c and S. Pineda Montoya, \emph{Seven series for $1/\pi$ of types IX and X}, preprint, 2026.
\bibitem{Mil65} J. W. Milnor, \emph{Topology from the Differentiable Viewpoint}, The University Press of Virginia, Charlottesville, VA, 1965.
\bibitem{Sun14} Z.-W. Sun, \emph{On sums related to central binomial and trinomial coefficients}, in: Combinatorial and Additive Number Theory: CANT 2011 and 2012, Springer Proc. Math. Stat. \textbf{101}, Springer, New York, 2014, pp.~257--312. \doi{10.1007/978-1-4939-1601-6_18}. Conjecture~VII is in Section~5 of \arxiv{1101.0600v25}.
\bibitem{SunList} Z.-W. Sun, \emph{List of conjectural series for powers of $\pi$ and other constants}, preprint, \arxiv{1102.5649v47}, 2014.
\bibitem{Sun21} Z.-W. Sun, \emph{New type series for powers of $\pi$}, preprint, \arxiv{2110.03651v8}, 2~June 2022; announced there as to appear in J. Comb. Number Theory. \doi{10.48550/arXiv.2110.03651}.
\bibitem{SunTalk} Z.-W. Sun, \emph{Combinatorial congruences and infinite series involving binomial coefficients}, slides of a talk at Graz University of Technology, 8 May 2026, \href{https://imsc.uni-graz.at/AlgNTh/slides/Slides_080526.pdf}{\nolinkurl{imsc.uni-graz.at/AlgNTh/slides/Slides_080526.pdf}}.
\bibitem{Zud14} W. Zudilin, \emph{A generating function of the squares of Legendre polynomials}, Bull. Aust. Math. Soc. \textbf{89} (2014), no.~1, 125--131. \doi{10.1017/S0004972713000233}. Numbers of displays refer to \arxiv{1210.2493v2}.
\end{thebibliography}
\end{document}